\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.12in,headheight=15pt,headsep=17pt,footskip=32pt]{geometry}
\usepackage{microtype,enumitem}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Ian D'Ambrosio},pdftitle={The joint path law of r particles determines the random drift law exactly when (r+1) alpha >= 1}}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\B}{\mathsf B}

\newcommand{\cD}{\mathcal D}
\newcommand{\cI}{\mathcal I}

\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}

\newcommand{\cX}{\mathcal X}
\newcommand{\dd}{\,d}
\newcommand{\vol}{\mathrm{vol}}
\newcommand{\osc}{\operatorname{osc}}
\newcommand{\diver}{\operatorname{div}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}

\newcommand{\one}{\mathbf 1}

\newcommand{\lead}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\title[The particle threshold for random drifts]{The joint path law of $r$ particles determines the random drift law exactly when $(r+1)\alpha\ge 1$}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt]Nth Research Collective}
\date{27 December 2026}
\begin{document}
\begin{abstract}
On a closed connected Riemannian manifold of positive dimension, consider $r$ particles with independent noises and a common random drift.
Their joint path law on the infinite future determines the drift law throughout our class exactly when $(r+1)\alpha\ge1$.
We assume uniform bounds on all spatial derivatives and temporal continuity.
The scalar potential of the gradient part is $\alpha$-H\"older in time.
Below the threshold, mutually singular stationary mixing laws give identical labelled equilibrium path laws on the whole line.
Above the threshold and at equality, one infinite binary record suffices under stationarity, ergodicity and a generic sensor assumption.
The proof gives a criterion for restricted Laplace tests on H\"older paths in terms of the least degree of a vanishing polynomial.
\end{abstract}
\maketitle

\section*{Introduction}
A clock rings at random. Each time, choose one of $r$ diffusing particles
uniformly and toss a coin whose bias depends on its position. Keep just the
bit. Throw away the time, the position and the name of the particle.
Even the space in which this happens and the bias function can be unknown.

We compare stationary ergodic models whose biases both belong to the generic classes in Theorem~\ref{main}.
One infinite string determines the particle count, the manifold, its metric, the bias and the drift law up to isometry when
\[
 \boxed{\qquad (r+1)\alpha\ \ge\ 1 .\qquad}
\]
Here $\alpha$ measures time regularity of the scalar potential in the gradient
part of the drift. The clock is Poisson with known rate, the diffusivity is
known and Section~\ref{sec:model} gives the uniform spatial bounds.
All particles see the same field and have independent molecular noise.
The reconstruction uses limiting frequencies of finite words. It identifies a law, not the realized drift.
We give no statistical rate for finite records.

\lead{Why this exponent?}
Interpolation predicts the threshold. On intervals of length $h$, the first unmatched term costs $O(h^{(r+1)\alpha})$ per interval.
Summing over $O(1/h)$ intervals gives no decay at equality.
A particle can test one spatial value over a short interval, so $r$
particles together can match all terms through degree $r$ in a test of
small changes in the potential. The first missing degree is
$r+1$, and at the exact scale where its errors accumulate one can read the
error itself by amplifying a test on a shrinking interval. Below that scale
we can construct two laws whose difference requires $r+1$ factors at
the very same instant to detect.

\lead{What if every particle is filmed continuously?}
When $(r+1)\alpha<1$, two mutually singular, stationary mixing laws of
gradient drifts can give exactly the same joint law of the $r$ labelled
continuous paths on the whole real line. This happens even on a known circle
with spatially analytic forces. One more particle distinguishes the two laws.
For these laws an extra particle, even with the bit sensor, reveals
more than perfect tracking of all the others.

\lead{Can a force leave no trace at all?}
On a fixed circle one can prescribe any positive rate of mutual information
between a particle and its environment while the particle has exactly the
law of free Brownian motion. The field is stationary, mixing and analytic in
space. Its time modulus is bounded by a constant times
$\sqrt{h\log(e/h)}$. A bound by a constant times $\sqrt h$ would force the
field to vanish. Two particles suffice to identify its law from bits
(Theorem~\ref{free}).

\section{The experiment and the threshold}\label{sec:model}
Let $M$ be a smooth closed connected Riemannian manifold of positive
dimension $d$. We use normalized volume, $\Delta=\diver\nabla$, and time
units in which the clock has rate one. Conditional on a random vector field
$b$, the particles are independent diffusions with generator
\begin{equation}\label{gen}
                 L_t^b=\Delta+b(t,\cdot)\cdot\nabla .
\end{equation}
They see the \emph{same} sample of $b$. The coefficient of $\Delta$ fixes
the scale of the unknown metric. A field is identified with its time path
in the space of smooth vector fields, with local uniform convergence in time
in all spatial $C^j$ norms. All laws use the Borel sigma fields.

\lead{The class.}
Fix $o\in M$ and write
\begin{equation}\label{hodge}
 b=A+2\nabla\phi,\qquad \diver A=0,\qquad \phi(t,o)=0 .
\end{equation}
This is unique by solving $2\Delta\phi=\diver b$ with the given
normalization. The continuous dependence in smooth spatial topology follows
from elliptic regularity on the closed manifold. In class $\cD_\alpha$,
$0<\alpha\le1$, $A,\phi$ are continuous in time with values in $C^\infty$,
and there are deterministic finite constants $C_j,H$ such that almost surely
\begin{align}
 \sup_t\big(\|A(t)\|_{C^j}+\|\phi(t)\|_{C^j}\big)&\le C_j
                 &&(j=0,1,\ldots),\label{bound}\\
 \|\phi(t)-\phi(u)\|_\infty&\le H|t-u|^\alpha
                 &&(|t-u|\le1). \label{holder}
\end{align}
The bounds need not be known and may differ between models. Changing $o$
at most doubles $H$. No time modulus beyond continuity is imposed on $A$.
All these conditions are Borel by countable tests. In particular, for
a solenoidal field one can take $\alpha=1$. The law of $b$ is equivalent
to the law of the ordinary two-parameter flow it generates. Indeed the
ODE solution maps depend continuously on the field on bounded time
windows by Gronwall's inequality, and $b(t,x)$ is the right derivative
at $s=t$ of the flow from $(t,x)$ to time $s$. Thus equality of flow
laws implies equality of field laws by taking difference quotients in
charts at countably many points and times.

\lead{Two initializations.}
In a \emph{launched} experiment time starts at zero, with a prescribed
tuple $\mathbf x=(x_1,\ldots,x_r)$, repetitions allowed. We compare the
laws of records. In a \emph{stationary} experiment the law of $b$ on
$\R$ is stationary and ergodic for the real translation action. Given
$b$, each particle has the unique law on the whole line with transitions
\eqref{gen}, obtained by starting in the remote past. Existence and
uniqueness are proved in Section~\ref{sec:rigid}. Its position at zero
can depend on $b$. The particles are conditionally independent on the
entire line.

\lead{The observation.}
Let $f:M\to(0,1)$ be smooth. At successive times $T_n$ of an independent
Poisson process on $(0,\infty)$, retain a bit $D_n$. Given paths and times,
the bits are independent with
\begin{equation}\label{coin}
 \PP(D_n=1\mid Y,T)=S(T_n),\qquad
 S(t)=r^{-1}\sum_{a=1}^r f(Y_t^a).
\end{equation}
This implements the uniform hidden choice on page one. In particular
there is one common string. By generic we mean membership in the explicit
residual set of Section~\ref{sec:geometry}, simultaneous for all $r$.
Both models being compared must satisfy that condition.

\begin{thm}[The particle threshold]\label{main}
Within $\cD_\alpha$ the following statements hold.
For every conclusion from bits, assume that both sensors satisfy
\textup{(G1)--(G3)} of Section~\ref{sec:geometry} on their respective manifolds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The law of the string always determines $r$, $M$ with its metric,
and $f$ up to a common isometry. It determines the law of the labelled
paths, allowing a permutation of the initial tuple in the launched case.
\item If $(r+1)\alpha\ge1$, the joint law of the labelled paths on
$[0,\infty)$ determines the full law of $b$ in the corresponding
experiment. Thus so does the string law, up to the same isometry.
In the stationary case the limiting frequencies of all finite words in
\emph{a single string} almost surely suffice.
\item If $(r+1)\alpha<1$, on every such $M$ there are two mutually
singular stationary mixing laws of gradient fields with identical
$r$-path laws on $\R$. There are also two mutually singular launched
field laws for each prescribed tuple, with identical $r$-path laws
on $[0,\infty)$ and drifts zero after time one. In each pair the
$(r+1)$-path laws differ. All the examples can be spatially real analytic
on the flat circle.
\end{enumerate}
\end{thm}

Here mixing means $\PP(E\cap\theta_t^{-1}F)\to\PP(E)\PP(F)$ for all
measurable events of the field. The launched pair may depend on the tuple.
The stationary assertion uses the equilibrium initialization above.
The one-string assertion comes with a single Borel reconstruction
rule (Proposition~\ref{decode}). It is a statement about infinite data.
It gives neither a rate of statistical convergence nor the particular
realization of the drift. A constant sensor, for example, would give no
spatial information.

\lead{Consequences.}
The least sufficient number in the worst case is
$\max\{1,\lceil1/\alpha\rceil-1\}$. One particle suffices at $1/2$ and
two at $1/3$. The laws below the threshold can be chosen in
$\cD_\beta$ for any $\max\{\alpha,1/(r+2)\}<\beta<1/(r+1)$.
The extra particle then works by part (ii). A generic sensor has no
nonidentity symmetry preserving it, as follows from the separating
coordinates in Section~\ref{sec:geometry}. Hence the distinction also
holds for the bit laws with that same sensor.

\lead{Organization.}
Sections~\ref{sec:transform}--\ref{sec:diagonal} prove the underlying
degree theorem for restricted Laplace transforms. Sections~\ref{sec:actions}--\ref{sec:rigid}
apply it to diffusions, including the exact finite-time ambiguity.
Sections~\ref{sec:polymer}--\ref{sec:stationary} construct the indistinguishable
laws. Sections~\ref{sec:geometry}--\ref{sec:bits} recover the geometry
and the path law and justify single-record recovery.
Section~\ref{sec:free} treats the case of a perfectly Brownian observed
law. A comparison with earlier work follows the proofs.

\lead{Where the number $r+1$ comes from.}
Fix $m$ sites and a spare basepoint. The numbers of particles assigned
to the $m$ sites form the integer simplex of total size at most $r$.
Evaluations there determine a polynomial through degree $r$. In a short
interval of length $h$, the first unaccounted term in an exponential
test is therefore of size $O(h^{(r+1)\alpha})$. There are order $1/h$
intervals. This calculation predicts the line in Theorem~\ref{main}
but leaves open both the behavior on the line and whether an error below
it can actually come from two positive probability laws. These are the
two parts of the next theorem.

\section{A degree theorem for path laws}\label{sec:transform}
Work on $[0,1]$ by time rescaling. Put $\cX_m=\{X\in C([0,1],\R^m):
X(0)=0\}$. A step function $p$ with value $p_I$ on each interval $I$
of a finite partition tests a path by
\[
 J_p(X)=\sum_I p_I\cdot\Delta_I X,\qquad
 \Delta_{[u,v]}X=X(v)-X(u).
\]
Endpoint conventions for $p$ have no effect. Write $[X]_\alpha$ for the
usual H\"older seminorm. Let $S\subset\R^m$ contain $0$ and span $\R^m$.
Define
\[
 d(S)=\min\{\deg P:P\ne0\text{ a real polynomial on }\R^m,\ P|_S=0\},
\]
using $+\infty$ for the empty minimum. Thus $d(S)\ge2$.

\begin{thm}[Degree theorem]\label{degree}
For finite positive measures $\rho$ on $\cX_m$ carried by
$[X]_\alpha\le B$ for some finite $B$, the quantities
\begin{equation}\label{restricted}
                 \int e^{J_p(X)}\dd\rho(X),\qquad p\text{ taking values in }S,
\end{equation}
determine $\rho$ for the entire class if and only if $\alpha d(S)\ge1$.
If $\alpha d(S)<1$, there are mutually singular probability measures
with identical data in every such ball of positive radius.
\end{thm}

For the particle problem the important example is
\[
 S_{r,m}=\{a\in\N_0^m:\textstyle\sum_i a_i\le r\}.
\]
Here $\N_0$ denotes the nonnegative integers. The polynomials
$\prod_i\binom{p_i}{a_i}$, $a\in S_{r,m}$, give a triangular evaluation
matrix with diagonal one when ordered by total degree. They form a basis
through degree $r$. The polynomial $\prod_{j=0}^r(p_1-j)$ vanishes on
the set, so $d(S_{r,m})=r+1$.

\lead{The scalar prototype.}
If $S=\{0,1\}$, the observations allow multiplication, on distinct
intervals, of terms $1+p(e^{\Delta X}-1)$ for arbitrary real $p$.
For small increments their logarithms begin with
\[
         p\Delta X-\tfrac12(p^2-p)(\Delta X)^2 .
\]
The linear terms add exactly. At $1/2$-H\"older regularity the second
terms need not go away. On a cell of length $\delta$ take
$p=z/\sqrt\delta$ after the first limiting operation. The linear
term then grows at most linearly in $z$, and the residual quadratic
term can be separated by its faster growth. To do this inside a mixing
law we will recover \emph{all joint moments} of local averages of the
exponentials before sending $z$ to infinity.

\subsection{Interpolation leaves a tensor at equality}
Suppose $\alpha d(S)\ge1$. Choose a finite integer $k\ge2$ with
$1/k\le\alpha$ and $k\le d(S)$. Two candidate measures have the same mass
by $p=0$. Discard the trivial zero case and normalize to probabilities.
Use one common bound $B$ on $[X]_{1/k}$.
Choose nodes $a_i\in S$ unisolvent for polynomials of degree $\le k-1$,
including $0$. Indeed the evaluation functionals span the dual by the
definition of $d(S)$, and the evaluation at $0$ extends to a basis among
them. Let $\ell_i$ be the corresponding Lagrange polynomials.
With Euclidean tensor inner product put
\[
 R(p)=\frac{p^{\otimes k}-\sum_i\ell_i(p)a_i^{\otimes k}}{k!}.
\]
For bounded $p$, Taylor expansion and interpolation through degree $k-1$
give, uniformly for small $v$,
\begin{equation}\label{interp}
 \log\left(\sum_i\ell_i(p)e^{a_i\cdot v}\right)
       =p\cdot v-\ip{R(p)}{v^{\otimes k}}+O(|v|^{k+1}).
\end{equation}
The sum is positive near $v=0$ since it equals $1$ there. To see the
error after taking logarithms, subtract $e^{p\cdot v}$ before dividing
by it, then use $2k\ge k+1$.

Let $\cP_n$ denote the dyadic intervals of length $h=2^{-n}$, and put
$Q_n(t)=(\Delta_I X)^{\otimes k}/h$ on $I\in\cP_n$. This takes values in
symmetric tensors and is bounded by $B^k$. For the two candidates, extract a
common subsequence along which the joint laws of $(X,Q_n)$ converge on the
compact product of the H\"older ball in the uniform topology and the
$L^\infty$ ball in the weak star topology. The latter is metrizable by
separability of $L^1$. Call the limiting pair $(X,Q)$, using the same
notation under either candidate. Its first marginal is the original law.

For any fixed dyadic step function $p$ with \emph{arbitrary} vector values,
multiply the sums in \eqref{interp} over the cells at level $n$ refining
$p$, with $v=\Delta_I X$. Its integral is known by expanding and using
\eqref{restricted}. The total remainder in the logarithm is $O(h^{1/k})$,
and the other terms in that logarithm are bounded for fixed $p$. The two
models therefore agree on
\begin{equation}\label{twisted}
 \E e^{L_p},\qquad
 L_p=J_p(X)-\int_0^1\ip{R(p(t))}{Q(t)}\dd t .
\end{equation}
Indeed the expectations of the interpolated products agree at each finite
level. The conclusion holds for every fixed $p$ on that same subsequence,
by continuity of each limiting test. For strictly smoother paths $Q_n$ goes to zero uniformly
under the stronger bound. At equality we must determine its contribution.

\subsection{Reading the error from the tests}
We now treat the limiting laws as fixed. We can use the strong $L^1$
topology for $Q$ when taking a \emph{second} limit. This changes no
measurable information. On the bounded ball the $L^1$ norm of a difference
from a fixed function is Borel for the weak star topology by duality
against a countable dense family of bounded simple tests, and $L^1$ is
separable. The reverse measurability follows by truncating the $L^1$
functions used to test weak star convergence.

For $\delta=2^{-j}$ write $I_\delta(t)$ for the containing cell and
\[
 v_\delta(t)=\delta^{-1/k}\Delta_{I_\delta(t)}X,\qquad
 \eta_\delta(\dd t,\dd v)=dt\,\delta_{v_\delta(t)}(dv).
\]
Here $\delta_v$ denotes the unit point mass at $v$. The first marginal
is Lebesgue measure and $|v|\le B$. By tightness pass
to a common further sequence along which $(X,Q,\eta_\delta)$ converges in
law to $(X,Q,\eta)$ for each of the models, using strong $L^1$ for $Q$
and weak convergence of measures for $\eta$. Indeed the $(X,Q)$ marginal
is fixed and the last space is compact. No joint convergence of the
original $Q_n$ in strong topology is required.

Fix a dyadic $p$. If $I$ is a single $\delta$-cell refining $p$ and $z$ is
fixed, the change in $L_p$ on adding $\delta^{-1/k}z\one_I$ to $p$ is
\begin{equation}\label{pulse}
 z\cdot v_\delta|_I
  -\frac{1}{k!}\ip{z^{\otimes k}}{\overline Q_I}
  +O_{p,z,B}(\delta^{1/k}),\qquad
 \overline Q_I=\delta^{-1}\int_I Q(t)\dd t .
\end{equation}
In fact $p^{\otimes k}/k!$ is the top homogeneous part of $R$ and
$\delta(\delta^{-1/k})^{k-1}=\delta^{1/k}$. All the tests used here
are already known by \eqref{twisted}, for each $\delta$ separately.
In particular \eqref{interp} is never used with a test value growing
as its own mesh shrinks.

For $z\in\Q^m$ define a positive measure by
\[
 H_z(dt)=\int
 \exp\left(z\cdot v-\frac{1}{k!}\ip{z^{\otimes k}}{Q(t)}\right)\eta(dt,dv).
\]
We claim that the two models agree on
\begin{equation}\label{momH}
 \E\left[e^{L_p}\prod_{a=1}^l \int w_a\dd H_{z_a}\right]
\end{equation}
for all finite lists of rational vectors and continuous time weights $w_a$.
To verify this, integrate the known expectation in \eqref{twisted} with
pulses as in \eqref{pulse} on the cells of $t_1,\ldots,t_l$, weighted by
$\prod_a w_a(t_a)\,dt_a$. Use only distinct cells. On those cells the
changes add, with uniformly bounded exponent and vanishing error. One
can restore the omitted tuples in the resulting product integral at cost
$O(\delta)$ since their volume is at most $\binom l2\delta$.
Replace each cell average by $Q(t_a)$. The integrated error is bounded
by a constant times the expected $L^1$ error of dyadic averaging, which
vanishes by approximation by continuous functions and bounded convergence.

Finally the map
\[
 (Q,\eta)\longmapsto
 \int w(t)\exp\left(z\cdot v-\ip{z^{\otimes k}}{Q(t)}/k!\right)\eta(dt,dv)
\]
is continuous on these spaces with the stated bounds and first marginal.
Indeed, on the bounded ranges in question the integrand is Lipschitz
in the tensor with some constant $C$. Since every time marginal is $dt$,
replacing $Q$ by $Q'$ costs at most $C\|Q-Q'\|_1$ for every $\eta$.
Approximate a fixed $Q$ in strong $L^1$ by continuous tensors projected
onto the same closed ball. Each approximation gives a weakly continuous
function of $\eta$, and the bound gives uniform convergence. The same
bound for varying $Q$ gives joint continuity. The factor $e^{L_p}$ is
bounded continuous as well.
This proves \eqref{momH}.

Each $H_z$ has a deterministic mass bound depending on $z$. Thus
\eqref{momH} determines the joint law of the countable list $(H_z)$ under
the finite measure with weight $e^{L_p}$, by compact moment determinacy
applied to integrations against a countable dense set of weights. But for
almost every $t$, simultaneously for all rational $z$,
\begin{equation}\label{readerror}
 \lim_{n\to\infty}n^{-k}\log\frac{dH_{nz}}{dt}(t)
               =-\ip{z^{\otimes k}}{Q(t)}/k!.
\end{equation}
Indeed disintegrate $\eta$ over time. The logarithm contributed by the
conditional average of $\exp(nz\cdot v)$ is between $\pm n|z|B$.
Dyadic differentiation supplies measurable versions of all the densities.
Polarization gives the whole symmetric tensor, measurably as an $L^1$
element, for instance by forming its dyadic averages and passing to
the $L^1$ limit.

We now know the law of $Q$ under the weight $e^{L_p}$.
Integrating $\exp(\int\ip{R(p)}{Q}\dd t)$ under it gives $\E e^{J_p(X)}$.
The ordinary Laplace transforms of all dyadic increments now agree.
They determine the bounded finite-dimensional laws, and continuity gives
the path law. This proves the positive assertion of Theorem~\ref{degree}.

\section{A signed measure on the time diagonal}\label{sec:diagonal}
The reverse direction needs actual finite measures on uniformly regular
paths. A formal derivative of a point mass would give the right algebra
but would not do this. We first give a finite-dimensional estimate that
keeps the total variation cost nearly independent of the number of cells.

To see the issue, suppose for a moment there are $D$ disjoint groups of
variables and one wants a density for which the sum of $D$ mixed
derivatives has small $L^1$ norm. Use a single random parameter $t$ for
all groups. If each mixed derivative acts like differentiation in $t$,
their sum on the conditional product acts like \emph{one} derivative by
the product rule. Integration by parts then charges only the density of
$t$. The next lemma makes this simulation accurate enough with positive
compactly supported densities. A tree of such parameters will handle
groups sharing variables.

\subsection{One local density}
Write $D_m=\partial_1\cdots\partial_m$. Constants in the next two lemmas
may depend on the fixed integer $k$, and may increase from line to line.
\begin{lemma}\label{local}
For every sufficiently large integer $L$ there is a common
$\lambda>0$ with $\lambda^{-1}\le C L^C$ such that, for
$1\le m\le k+1$ and $s=\pm1$, there are smooth probability densities
$g(x\mid t)$ supported inside $(-1,1)^m$, $|t|\le1$, satisfying
\begin{equation}\label{density}
 \|\partial_t g-s\lambda D_m g\|_1\le C e^{-cL}.
\end{equation}
All spatial derivatives using each coordinate at most once and the first
parameter derivative have $L^1$ norm at most $CL^C$, uniformly in $t$.
\end{lemma}

\begin{proof}
Put $G(x)=\exp(-L|x|^2)$ and $\lambda=(10L)^{-(k+1)}/8$.
On $[-1,1]$ the ratio of the $a$th derivative of $e^{-Lu^2}$ to itself
has modulus at most $(10L)^a$ for $0\le a\le L+1$. The ratios start at
$1,-2Lu$ and obey
$H_{a+1}=-2LuH_a-2LaH_{a-1}$, which proves the bound inductively.
On the cube let
\[
            U=\sum_{j=0}^L \frac{(s\lambda t)^j}{j!}\,D_m^j G .
\]
The sum of the absolute values of terms after the first is at most
$(e^{1/8}-1)G$. The same derivative bound shows that derivatives using
each coordinate at most once are bounded by $CL^C G$, as is $\partial_t U$.
In $(\partial_t-s\lambda D_m)U$ only the last differentiated spatial
term remains, bounded by $(1/8)^{L+1}G/L!$.
Multiply by a fixed smooth cutoff in the open cube, between zero and
one and equal to one on the half cube. All commutator terms have $L^1$
norm at most $CL^C e^{-L/4}$. The integral of the cut off function is
comparable to $L^{-m/2}$, and its derivative in $t$ is exponentially
small since the integral of a compactly supported mixed derivative is
zero. Normalization proves the lemma.
\end{proof}

\subsection{A sum of many derivatives}
For each of $k$ slots $j$ choose a level $l_j\in\{0,\ldots,N\}$ with
maximum $N$. Give that slot a variable $x_{j,J}$ at each $J\in\cP_{l_j}$.
Write $J_j(I)$ for the ancestor containing $I\in\cP_N$, allowing equality.

\begin{lemma}\label{tree}
For arbitrary signs $\epsilon_I\in\{-1,1\}$ there is a smooth probability
density $g_*$ supported inside the open unit cube $|x_{j,J}|<1$ such that
\begin{equation}\label{treeest}
 \left\|\sum_{I\in\cP_N}\epsilon_I
       \left(\prod_{j=1}^k\partial_{x_{j,J_j(I)}}\right)g_*
       \right\|_1\le C(N+2)^C .
\end{equation}
\end{lemma}
\begin{proof}
Keep the distinct occupied dyadic levels and join each node to its
ancestor at the preceding occupied level. All leaves have the same
depth. Add one parent above the entire forest, even if the first level
contains many nodes. Give that parent only a scalar $z_*$ with a fixed
smooth probability density $g_0$ compactly supported in $(-1,1)$.

At an ordinary node $v$ group the raw variables there into a vector $x_v$.
Give each internal ordinary node one more scalar $z_v$. Conditional on
the scalar $t$ of its parent, use Lemma~\ref{local} for $(x_v,z_v)$ at an
internal node, with sign $+1$, and for $x_v$ at a leaf, with its sign
$\epsilon_I$. Children are independent given the scalar. Take
$L=\lceil C_0(N+2)\rceil$ with $C_0$ sufficiently large. Integrate out all
the scalars to obtain $g_*$. For each finite tree this is a smooth density
of the required support.

Here are the error estimates. Let $P_v(\cdot\mid t)$ be the raw density
of the subtree given its parent scalar, and $\partial_v$ the product of
the raw derivatives at $v$. Let $D_v$ be the sum over paths from $v$ to
a leaf of the products of these operators including both ends, weighted
by the leaf signs. If a path contains $a$ ordinary nodes, then
\begin{equation}\label{induct}
 D_v P_v=(-1)^{a-1}\lambda^{-a}\partial_t P_v+E_v,\qquad
 \sup_t\|E_v\|_1\le C L^C e^{-cL}\,n_v ,
\end{equation}
where $n_v$ counts nodes in the subtree. The constants can depend on
$a\le k$. At a leaf this follows by division in \eqref{density}. At an
internal node, writing $w$ for its children, use
\[
 P_v=\int g_v(x_v,z\mid t)\prod_w P_w(\cdot\mid z)\dd z,\qquad
 D_v=\partial_v\sum_w D_w .
\]
The main terms from the children give their common coefficient times
$\partial_z\prod_w P_w$. Integrating by parts moves this derivative onto
$\partial_v g_v$, with a minus sign. By \eqref{density} the resulting
mixed derivative there equals $\lambda^{-1}\partial_t g_v$ up to an
$L^1$ error bounded by $CL^C e^{-cL}$. The child errors cost at most
$\|\partial_v g_v\|_1\sum_w\sup_z\|E_w\|_1$, with all other conditional
densities integrating to one. There are at most $k$ stages, so the factors
polynomial in $L$ remain polynomial. This proves \eqref{induct}.

At the added parent the main terms again combine into a \emph{single}
derivative of a product. Integration by parts costs at most
$\lambda^{-a}\|g_0'\|_1$, where $a$ is the common height below that parent.
The total error is bounded by $CL^C e^{-cL}k2^N$. The choice of $C_0$
absorbs the exponential count. This proves \eqref{treeest}.
\end{proof}

\subsection{Realization of a polynomial}
\begin{prop}\label{signed}
Let $P$ be a nonzero polynomial of degree $k$ on $\R^m$ with $P(0)=0$.
If $0<\beta<1/k$, then in every ball $[X]_\beta\le B$ with $B>0$
there are a probability $\mu$ and a nonzero finite real signed measure
$\nu$ of mass zero on $\cX_m$ such that for every step function $p$
\begin{equation}\label{diagonal}
 \int e^{J_p(X)}\dd\nu(X)
   =\left(\int_0^1 P(p(t))\dd t\right)\int e^{J_p(X)}\dd\mu(X).
\end{equation}
\end{prop}

\begin{proof}
First take $k$ separate coordinates and $P(p)=p_1\cdots p_k$.
Use the unnormalized Haar functions $h_{n,J}$ at level $n\ge0$, equal
to $+1,-1$ on the two halves of $J\in\cP_n$ and zero outside. Include
level $-1$ with $J=[0,1]$ and $h_{-1,J}=1$. For slot $j$ put
\[
 c_{j,n,J}=|J|^{-1}\int_J p_j(t)h_{n,J}(t)\dd t,\qquad
 U_{n,J}(t)=|J|^{-1}\int_0^t h_{n,J}(u)\dd u .
\]
Then $J_{p_j}(U_{n,J})=c_{j,n,J}$.

For each ordered tuple $\mathbf n=(n_1,\ldots,n_k)$, $n_j\ge-1$, take
$l_j=\max(0,n_j)$ and $N=\max_j l_j$. The tuple's contribution to the
integral of the product of the Haar expansions is
\begin{equation}\label{haar}
 2^{-N}\sum_{I\in\cP_N}\epsilon_I\prod_{j=1}^k c_{j,n_j,J_j(I)},\qquad
 \epsilon_I=2^N\int_I\prod_j h_{n_j,J_j(I)}(t)\dd t .
\end{equation}
If there is a nonconstant finest Haar factor, all such factors on $I$
are identical and all strictly coarser ones are constant there. Thus
either all signs are zero or they are all $\pm1$. The all-constant
case has sign one. Drop the zero tuples.

For each retained tuple independently choose its block of variables
$x^{\mathbf n}$ with density $g_{\mathbf n}$ from Lemma~\ref{tree}. Set
\begin{equation}\label{pathseries}
 X_j=\sum_{\mathbf n} a_{\mathbf n,j}
       \sum_{J\in\cP_{l_j}}x^{\mathbf n}_{j,J}U_{n_j,J},\qquad
 a_{\mathbf n,j}=\varepsilon\,2^{-\beta l_j}(N+2)^{-k-3}.
\end{equation}
The inner sum is bounded by one and Lipschitz with constant $2^{l_j}$,
since the nonconstant primitives vanish at both ends of their supports.
It has $\beta$-seminorm at most $2\,2^{\beta l_j}$. At most $(N+2)^k$
tuples occur for each $N$, so the series converges uniformly in
$\beta$-norm for all choices of variables. Take $\varepsilon>0$ small
enough for the prescribed ball. Denote the resulting law by $\mu$.

Write $D_{\mathbf n}$ for the sum of mixed derivatives in
\eqref{treeest}. Replace one block density in the product law by
\[
       (-1)^k\frac{2^{-N}}{\prod_j a_{\mathbf n,j}}\,
                          D_{\mathbf n}g_{\mathbf n}.
\]
Push this signed measure forward by \eqref{pathseries} and sum over
the replaced block. This defines $\nu$ in total variation, since each
norm is at most
\[
 C\varepsilon^{-k}(N+2)^C\,2^{-N(1-k\beta)}
\]
by \eqref{treeest}. Integration by parts in the replaced block multiplies
the original transform by precisely \eqref{haar}. The other blocks
retain their original probability law. To sum the contributions, truncate
every Haar expansion after the same level. The partial sums are dyadic
averages converging almost everywhere to the step functions and bounded
by their supremum norms. Their product integrals converge by domination,
and the signed series converges absolutely on each test because $J_p$ is
bounded on the path ball. This gives \eqref{diagonal}.

For a general polynomial, use one independent construction per monomial
of positive degree, of the appropriate number of slots. Map each slot
to the coordinate of its factor, adding paths in coinciding coordinates,
and sum the independent paths. Shrink each ball beforehand so their
image sum fits the required ball. For the signed measure replace a single
monomial's law by its signed measure, weight by its coefficient and sum
these replacements. The product formula for independent transforms yields
\eqref{diagonal}. At $p=0$ the signed mass is zero, and a constant $p$
with $P(p)\ne0$ proves nonvanishing.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{degree}]
Choose a polynomial of minimal degree vanishing on $S$, and take
$\alpha\le\beta<1/d(S)$ in Proposition~\ref{signed}. The positive and
negative parts of $\nu$ have the same strictly positive mass. Dividing
by that mass gives the asserted pair.
\end{proof}

\section{From a mixture of paths to deterministic actions}\label{sec:actions}
Let $T>0$ and use a fixed launched tuple. Write $\B_x$ for the law of
Brownian motion with generator $\Delta$ started at $x$, and set
\begin{equation}\label{pot}
 V_b=\tfrac12\diver b+\tfrac14 |b|^2,\qquad
 \cA_b(\gamma)=\int_0^T
  \left(\tfrac12\ip{b(t,\gamma(t))}{\dot\gamma(t)}
                        -V_b(t,\gamma(t))\right)\dd t
\end{equation}
for piecewise smooth curves. The next argument compares laws to Brownian
motion on the same manifold, so geometric terms common to both disappear.
It also handles drifts with only continuous time dependence.

\begin{lemma}[Testing with a moving density]\label{trap}
The mixed $r$-path law on $[0,T]$ determines
\begin{equation}\label{action}
             \E_b\exp\left(\sum_{a=1}^r\cA_b(\gamma_a)\right)
\end{equation}
for every tuple of piecewise smooth curves starting at $\mathbf x$.
\end{lemma}
\begin{proof}
For one particle the density of the diffusion law relative to $\B_x$ is
\begin{equation}\label{girs}
 G_b(Y)=\exp\left(\tfrac12\int b^\flat\circ dY-
                              \int_0^T V_b(t,Y_t)\dd t\right).
\end{equation}
Here $b^\flat$ is the metric dual one-form. Indeed the Brownian martingale
integral has bracket $2\int |b|^2dt$ and the Stratonovich correction
to its covariant It\^o integral is $\int\diver b\,dt$. This gives
\eqref{girs} by Girsanov's theorem. For time-continuous forms the integral
in this formula is defined by this correction or equivalently by smooth
time approximation in $C^1$ in space. Such convergence holds in probability
also under equivalent laws. Jointly measurable versions, when needed under
a mixing measure, follow by simple stochastic integral approximations in
the product of that measure with Wiener measure. Equivalently $b\mapsto
G_b$ is continuous into $L^1(\B_x)$, by the It\^o isometry and exponential
moment bounds on bounded sets.

Choose a piecewise smooth spatial vector field $w_t$ whose flow from $x$
traces $\gamma$. It exists by local extensions of the tangent vectors in
charts and a finite partition of the time interval. For $0<e<T/2$ first
run free Brownian motion up to time $e$. On $[e,T]$ let
\[
 \sigma(t)=T(t-e)/(T-e),\qquad
 w^e_t=\sigma'(t)w_{\sigma(t)}.
\]
Transport the Brownian density at $e$ by the ordinary flow of $w^e$ and
denote the resulting positive smooth spatial densities by $\rho_t^e$.
The heat kernel is smooth and strictly positive for positive times by the
heat equation and strong maximum principle. Use on this interval the
diffusion with drift
\[
                 w_t^e+\nabla\log\rho_t^e .
\]
For fixed $e$ it is bounded, hence the full testing law $R_e$ is equivalent
to $\B_x$. Its marginal densities on this interval are $\rho_t^e$ since
the forward equation reduces to
$\partial_t\rho_t^e=-\diver(\rho_t^e w_t^e)$. Uniqueness follows by
duality with the backward equation. They concentrate uniformly in time
on $\gamma(t)$ as $e\downarrow0$, by concentration at $x$ at time $e$,
uniform continuity of the ordinary flow and $\sigma(t)-t\to0$ uniformly.

On the interval $[e,T]$ the reversed process has drift
$-w^e+\nabla\log\rho^e$ at the corresponding forward times. For clarity,
if $L$ is the forward generator and $L^*$ its volume adjoint, the
backward transition over a small interval acts on $a$ by propagating
$a\rho$ with the adjoint and dividing by the arrival density. Expansion
gives generator $(L^*(a\rho)-aL^*\rho)/\rho$, which gives this drift.
This computation on each smooth time interval proves the reversed
martingale problem by the Markov property.

For a one-form $u^\flat$ write $M^+,M^-$ for its forward and reversed
martingale integrals over this interval, reversing the time argument of
$u$ in the latter. Subtract the two Stratonovich formulas, using that the
line integral reverses sign. This gives
\begin{equation}\label{fb}
 \int_e^T u^\flat\circ dY
     =\int_e^T\ip{u}{w^e}(t,Y_t)\dd t+\tfrac12(M^+-M^-).
\end{equation}
Each bracket is $2\int_e^T|u(t,Y_t)|^2dt$. The formula first holds for
smooth forms by symmetric sums, then for continuous time dependence by
approximation for each $e$. In particular all exponential moments of
the absolute value of this integral for $u=b$ are uniformly bounded in
$e,b$, by the exponential martingale bound and Cauchy--Schwarz. The
initial segment is Brownian, with the same conclusion, and its integral
tends to zero in probability.

To obtain convergence to the deterministic line integral, fix $b$.
For any $\eta>0$ choose a smooth function $a(t,y)$ with
$|\nabla a(t,\gamma(t))-b(t,\gamma(t))|\le\eta$ uniformly. Local linear
functions in charts give the required differential at one time, hence
within $\eta$ in a time neighborhood, and a smooth time partition of
unity combines them. For $u=\nabla a$ the ordinary Stratonovich chain
rule gives the limit by concentration of the endpoint and time marginals,
including the integral of $\partial_t a$. For $u=b-\nabla a$, the limit
superior of $\E_{R_e}\int_e^T |u|^2dt$ is at most $T\eta^2$. Formula
\eqref{fb} bounds the $L^2$ error by a constant times $\eta$ in the
limit, and the deterministic line integral of the difference satisfies
the same bound. Send $\eta$ to zero. The $V_b$ term converges by marginal
concentration as well. Thus under $R_e$, $G_b$ tends in probability to
$e^{\cA_b(\gamma)}$, with all fixed positive moments bounded uniformly
in $e,b$ for the chosen curve.

Take independent such testing laws for the curves. The integral of the
observed density relative to product Wiener measure against the product
testing law is known, since the latter is equivalent to product Wiener
measure. By Tonelli it is the mixing average of the products of the
testing expectations of $G_b$. Uniform integrability and domination
give \eqref{action}.
\end{proof}

\subsection{What can be measured on a finite window}
Define the scalar path
\begin{equation}\label{Z}
 Z_b(t,y)=\phi(t,y)-\phi(0,y)+
            \int_0^t\big(V_b(u,y)-V_b(u,o)\big)\dd u ,
 \qquad \cI_b=(A,Z_b).
\end{equation}
Then $Z_b(t,o)=0$. On a shifted interval the initial time in this
formula is shifted too. This integrated form does not differentiate
$\phi$ in time. Given a tuple of terminal points $\mathbf y$, put
\begin{equation}\label{W}
 W_b(\mathbf y)=
 \exp\left(\sum_{a=1}^r[\phi(T,y_a)-\phi(0,x_a)]
                         -r\int_0^T V_b(t,o)\dd t\right).
\end{equation}

\begin{prop}\label{finite}
If $(r+1)\alpha\ge1$, the $r$-path law on $[0,T]$ from $\mathbf x$
determines the joint law of $\cI_b$ and those same paths. Two such
path laws agree exactly when the joint laws of $\cI_b$ and the terminal
tuple agree.
\end{prop}

\begin{proof}
\emph{Circulations.}
Fix the curves in \eqref{action}. Insert a trip from a point of the first
curve to a piecewise smooth loop, go around the loop an arbitrary
nonnegative integer number of times, and return by the reverse connector.
Use a shrinking time interval at the chosen time $t$. To rejoin the old
curve one can traverse its replaced short arc in the remainder of the
interval. The extra action converges to the repetition number times
$\tfrac12\oint b(t)^\flat$. Indeed the line lengths are bounded for
each fixed test, time continuity freezes the form and the connector
integrals cancel. The time integral over the shrinking interval vanishes.
This works one-sided at endpoints, and several loops at one time can be
concatenated. Uniform bounds justify dominated convergence for every
fixed finite choice of loops and repetitions.

Thus under the weight of \eqref{action} we know all joint nonnegative
integer moments of the exponentials of half the circulations. Each finite
list lies in a compact positive box. Taking logarithms after moment
determination recovers the weighted circulation law. A countable family
suffices, using dense times and piecewise smooth loops dense in piecewise
$C^1$ topology, obtained for example by chart approximation with a
countable choice of subdivisions and vertices. Equivalently take a
countable dense subset of the space of $C^1$ loops, using smoothing of
corners. The circulations equal those of $A$. Equality of all of them
for two solenoidal fields makes their dual difference exact at each time,
by path integration from $o$, and its potential harmonic, hence constant.
Continuous injective maps from a Polish space into a countable product
of real lines have Borel inverse on their image by Lusin--Souslin.
Apply this to the solenoidal path space. We can now test with any bounded
Borel function of $A$ and remove the factor
$\exp(\tfrac12\sum_a\int_{\gamma_a} A^\flat)$ by division, bounded for
each tuple of curves on the union of the two model classes with their
fixed bounds.

\emph{Waiting at sites.}
Partition $[0,T]$ into finitely many intervals $I$. During each, let each
particle stay at an arbitrary site $q_{a,I}$, using rapid connecting arcs
at the joins and at the initial and terminal times to respect $\mathbf x$
and $\mathbf y$. For frozen time the gradient line integral on a connecting
arc is the endpoint difference of $\phi$. Taking the limit as above,
these differences telescope. After removal of the $A$ term the observable
integrals are
\begin{equation}\label{sit}
 \E_b\left[F(A) W_b(\mathbf y)
      \exp\left(-\sum_{I,a}\Delta_I Z_b(\cdot,q_{a,I})\right)\right]
\end{equation}
for every bounded Borel $F$. For example a wait from $u$ to $v$ contributes
$\phi(u,q)-\phi(v,q)-\int_u^v V_b(t,q)\dd t$, with the $o$-term placed
in $W_b$. This derivation uses no time derivative of $\phi$.

Choose $m$ test sites and the additional site $o$. The numbers waiting at
the former can be any member of $S_{r,m}$ on each interval. Apply
Theorem~\ref{degree} to the vector of negatives of $Z_b$ at the $m$
sites, under the finite weight $\one_{\{A\in E\}}W_b(\mathbf y)$.
The time rescaling and the bounded integral in \eqref{Z} preserve the
required H\"older bound. Taking a countable dense family of sites gives
the full $\cI_b$ law weighted by $W_b(\mathbf y)$ for every $\mathbf y$.
Indeed continuous spatial values determine the functions and the inverse
on the smooth path space is Borel.

\emph{Removal of the weight.}
If $\cI_{b'}=\cI_b$, then $u=\phi'-\phi$ is continuously differentiable
in time by \eqref{Z}, and
\[
 \partial_tu+V_{b'}-V_b=c(t),\qquad c(t)=V_{b'}(t,o)-V_b(t,o).
\]
Since $b'=b+2\nabla u$, the potential difference is
$\Delta u+b\cdot\nabla u+|\nabla u|^2$. Consequently
\begin{equation}\label{doob}
 h(t,z)=\exp\left(u(t,z)-\int_0^t c(s)\dd s\right),\qquad
 (\partial_t+L_t^b)h=0,\qquad b'=b+2\nabla\log h .
\end{equation}
It\^o's formula or \eqref{girs} gives for the product path laws
$P_b,P_{b'}$ from $\mathbf x$
\[
 \frac{dP_{b'}}{dP_b}(Y)=\prod_a\frac{h(T,Y_T^a)}{h(0,x_a)}
                    =\frac{W_{b'}(Y_T)}{W_b(Y_T)}.
\]
In particular the finite path kernel $K_b(dY)=P_b(dY)/W_b(Y_T)$ is
constant on each fiber of $\cI$. It is Borel by \eqref{girs}.

For precision, under the average of two candidate environment laws
disintegrate given $\cI=i$, with marginal $\tau(di)$. Write each candidate
as its bounded density relative to this average. Given $i$, integrate
that density times $W_b(\mathbf y)$ under the conditional law to get
$w_j(i,\mathbf y)$ for candidate $j$. The weighted laws just identified
give $w_1=w_2$ $\tau$-almost everywhere for every fixed $\mathbf y$.
A countable dense set and continuity in $\mathbf y$ give equality for
all $\mathbf y$ off one null set. The conditional average $K_i$ of $K_b$
equals $K_b$ on the fiber almost surely. The joint laws of the invariant
and the paths therefore agree, since they are
\[
                  \tau(di)\,w_j(i,Y_T)\,K_i(dY).
\]
Conversely equality of the joint laws of invariant and endpoint makes
$w_1,w_2$ equal almost everywhere for $\tau(di)$ times the terminal
pushforward of $K_i$. The same formula gives equality of the path laws.
\end{proof}

\section{The effect of an infinite future}\label{sec:rigid}

\begin{lemma}[Uniform forgetting]\label{forget}
For all drifts satisfying a common supremum bound there is $q<1$
such that every one-unit transition contracts total variation distances
of probability laws and oscillations of bounded functions by a factor
at most $q$. The same holds for a
fixed number of independent coordinates given the drift, with possibly
different $q$.
\end{lemma}
\begin{proof}
The free one-unit heat kernel on the compact connected manifold has
positive minimum $a$. By Girsanov the second moment under the drifted
law of the inverse likelihood on a unit interval is at most a uniform
constant $C$, by the bounded bracket of the stochastic logarithm.
Cauchy--Schwarz gives for every set $E$
\[
       P^b_{t,t+1}(x,E)\ \ge\ C^{-1}a^2\vol(E)^2 .
\]
Either $E$ or its complement has volume at least $1/2$. Applying the
bound to either of two rows gives their total variation distance
(in the supremum over events convention) at most
$q=1-a^2/(4C)$. The two contractions follow by integrating bounded
functions with range in $[0,1]$ and by duality. Use the same argument
on the product manifold for several particles.
\end{proof}

For each two-sided deterministic field the arrival laws from ever earlier
starting times are Cauchy in total variation, independently of initial
distribution, by Lemma~\ref{forget}. The limits are consistent with
the transitions. They give a unique law on continuous two-sided paths by
the consistent finite-window laws. This assignment is measurable by
taking the limits from integer times, and commutes with real translations
by uniqueness. For $r$ particles the unique such law with product
transitions is the product of the single-particle laws.

\begin{proof}[Proof of Theorem~\ref{main}\textup{(ii)} for path data]
For a launch, Proposition~\ref{finite} at all integer $T$ determines
the entire law of $(A,Z_b)$ on the half-line, by consistency of
restriction. This pair determines $b$ pointwise on the field space.
Indeed if two fields have the same pair, use \eqref{doob} up to any $T$.
For fixed $t<T$, $h(t)=P^b_{t,T}h(T)$ by It\^o's formula.
The ratio $\max h(T)/\min h(T)$ is bounded independently of $T$ by
\eqref{bound}, since the time-only factor cancels. Hence
\[
 \frac{\osc h(t)}{\min h(t)}
 \le q^{\lfloor T-t\rfloor}
             \left(\frac{\max h(T)}{\min h(T)}-1\right).
\]
Sending $T$ to infinity forces $h(t)$ spatially constant. Thus $b'=b$.
The inverse is Borel on the image by Lusin--Souslin, applied to the
Borel space of paths satisfying the bounds (one can also just require
bounded $b,\phi$ and local smooth spatial continuity for this injection).

For stationary trajectories, disintegrate the observed path law at
the initial tuple $Y_0$. Given $b$ and $Y_0$, the future transition law
is that of a launch. Thus for almost every tuple the launched assertion
recovers the conditional law of the future field. Integrating over
tuples gives its unconditional law and stationarity supplies the entire
two-sided law.
\end{proof}

\lead{Why waiting matters.}
On a fixed finite interval no finite $r$ suffices for arbitrary smooth
gradient mixtures. For example let $\psi$ be a nonconstant smooth
Laplacian eigenfunction, scaled to have supremum norm at most one, and
$h_\lambda(t)=1+\lambda e^{(T-t)\Delta}\psi$ for $|\lambda|\le1/2$.
This is positive and backward caloric. For $b_\lambda=2\nabla\log h_\lambda$
the joint path density relative to Brownian motion is
\[
         \frac{\prod_a(1+\lambda\psi(Y_T^a))}
                     {\prod_a h_\lambda(0,x_a)} .
\]
Choose two different probabilities on the parameter interval with matching
moments through order $r$, by taking the two normalized signs of a
nonzero null vector of the evaluation matrix of $1,\lambda,\ldots,\lambda^r$
at $r+2$ distinct points. Reweight both by the denominator and normalize.
The normalizers agree, and the displayed formula gives identical path
laws. The drifts are distinct for distinct $\lambda$, as is seen at $T$.
This ambiguity has a different origin from the one constructed next.

\section{Random potentials and the lower bound}\label{sec:polymer}
We give a path model for which the degree in Theorem~\ref{degree} has
a direct spatial meaning. Let $g=(g_1,\ldots,g_m)$ be smooth real
functions on $M$, vanishing at $o$, with values spanning $\R^m$.
Use a continuous $X:[0,T]\to\R^m$ with $X(0)=0$, and write
$F(t,z)=X(t)\cdot g(z)$. Define a positive, generally unnormalized
Brownian path kernel from $x$ by
\begin{equation}\label{energy}
 K_X^{\rm path}(x,dY)=
      \exp\left(-\int_0^T g(Y_t)\cdot dX(t)\right)\B_x(dY).
\end{equation}
We denote its terminal operator by $K_X$. The integral is defined componentwise
by integration by parts. On $[s,t]$ it is
\begin{equation}\label{ibp}
       F(t,Y_t)-F(s,Y_s)-\int_s^t X(u)\cdot dg(Y_u),
\end{equation}
with an ordinary It\^o integral against the semimartingale $g(Y)$.
It is additive and invariant under adding a constant to $X$.
For bounded $\|X\|_\infty$ and bounded duration the log weight has
uniform exponential moments of its absolute value at all fixed orders,
by the bounded drift and bracket in It\^o's formula for $g(Y)$.

\begin{lemma}[Normalization]\label{norm}
For a positive smooth terminal function $a$ let $h(t,z)$ be the expected
weight from $(t,z)$ to $T$ times $a(Y_T)$. Then
\[
 h=e^F v,\quad
 \partial_t v+\Delta v+2\nabla F\cdot\nabla v+
                 (\Delta F+|\nabla F|^2)v=0,\qquad v(T)=e^{-F(T)}a .
\]
The normalized path law $K_X^{\rm path}(x,dY)a(Y_T)/h(0,x)$ is a
diffusion with drift $b=2\nabla\log h$. Its invariant in \eqref{Z} is
\begin{equation}\label{recoverX}
                    A=0,\qquad Z_b(t,z)=F(t,z).
\end{equation}
Uniform bounds on duration, $\|X\|_\infty$, all spatial derivatives
of $a$ including order zero, and $1/\min a$ give uniform spatial $C^j$
bounds on $h,v,1/h,1/v$ for every $j$, and on $\partial_t v$.
A uniform $\beta$-H\"older bound on $X$ thus gives a uniform such time
bound on $b$ in every spatial $C^j$.
\end{lemma}

\begin{proof}
The last integral in \eqref{ibp} has drift $\Delta F$ and martingale
bracket density $2|\nabla F|^2$. Exponentiating its martingale part
changes the Brownian drift to $2\nabla F$ and leaves the scalar potential
$\Delta F+|\nabla F|^2$. Feynman--Kac gives the stated equation and a
positive lower bound as well as an upper bound for $v$.

Here are details on regularity for continuous $X$. Approximate it uniformly
by smooth paths. For smooth data use the classical linear parabolic
existence theorem on a closed manifold
\cite[Proposition 2.3 and Remark 2.4]{MM}. In reversed time the equation
has the form $\partial_s v=\Delta v+B\cdot\nabla v+C v$ with uniformly
bounded spatial derivatives of the coefficients of every order.
For each smooth approximation, extend the lower order coefficients
smoothly beyond the interval and cut them off there. The principal
tensor $g^{-1}$ stays fixed, so the cited result applies with order two.
Apply $\partial_s-\Delta-B\cdot\nabla$ to
$\sum_{i=0}^j|\nabla^i v|^2$. Commuting covariant derivatives past the
Laplacian gives curvature and its derivatives times derivatives of $v$
of order at most $i$ in the $i$th commutator. Differentiating the transport
and scalar terms after the leading transport cancels also costs order
at most $i$. The squared norm rule contributes $-2|\nabla^{i+1}v|^2$.
Thus the result is bounded above by a constant times the sum itself.
The maximum principle gives the claimed spatial bounds. The equation
then bounds the time derivatives in each spatial norm. Compactness,
the time-integrated equation and uniqueness by the maximum principle give
the result for continuous $X$ and continuous dependence for convergent
data in these norms. Formula \eqref{ibp} also passes to the limit by
It\^o isometry and uniform exponential moments.

The density process with terminal weight $a$ equals the weight up to
$t$ times $h(t,Y_t)/h(0,x)$, by conditioning. Substituting
\eqref{ibp} cancels the possibly rough endpoint $F(t,Y_t)$.
It\^o's formula for the remaining logarithm gives martingale integrand
$\nabla F+\nabla\log v$ against the Brownian martingale part, hence drift
$2\nabla\log h$ by Girsanov. Finally
\[
 V_b=\Delta\log h+|\nabla\log h|^2=\frac{\Delta h}{h}
                    =-\partial_t\log v .
\]
Insert $\phi(t,z)=\log h(t,z)-\log h(t,o)$ in \eqref{Z} to obtain
\eqref{recoverX}. The bounds on inverses and the time claim follow by
the lower bounds and the product rule.
\end{proof}

\begin{thm}[Spatial degree rule]\label{spatial}
On $[0,1]$ draw $X$ from an unknown law in a bounded $\alpha$-H\"older
ball with $X(0)=0$. Given $X$, run $r$ independent paths from a prescribed
tuple by normalizing \eqref{energy} with terminal function one. Put
\[
              S_g=\{-g(z_1)-\cdots-g(z_r):z_a\in M\}.
\]
The path law determines the law of $X$ throughout this class exactly
when $\alpha d(S_g)\ge1$. In the failure regime there are two mutually
singular probabilities $\mu_+,\mu_-$ on the path ball such that
\begin{equation}\label{rawidentity}
 \int \bigotimes_{a=1}^r K_X^{\rm path}(x_a,dY^a)\dd\mu_+(X)
 =
 \int \bigotimes_{a=1}^r K_X^{\rm path}(x_a,dY^a)\dd\mu_-(X)
\end{equation}
as finite measures, simultaneously for every starting tuple.
\end{thm}
\begin{proof}
For the positive direction use Lemma~\ref{trap} and the waits leading
to \eqref{sit}. That formula itself needs no threshold. Since $A=0$
and $Z_b=X\cdot g$, the resulting tests are precisely \eqref{restricted}
for $S_g$ under the fixed weight $W_b(\mathbf y)$, choosing a single
terminal tuple. This weight is positive and a known Borel function of
$X$ by Lemma~\ref{norm}. Theorem~\ref{degree} determines the weighted law,
and division recovers the desired law.

If $\alpha d(S_g)<1$, choose the singular pair given by
Theorem~\ref{degree}. For a fixed tuple of continuous paths and a uniform
partition with left endpoints $t_i$, test with
$p=-\sum_a g(Y_{t_i}^a)$ on the corresponding cells. Equality holds
before any Brownian integration. The exponents converge in Brownian
$L^2$ for each $X$ to the product log weight in \eqref{rawidentity}.
Indeed discrete integration by parts replaces $X$ in the last integral
of \eqref{ibp} by its right endpoint step approximation, deterministic
under this conditioning. The exponential moment bounds hold uniformly
also for these approximations. We therefore have $L^1$ convergence of
weights under either mixing measure times the product Brownian law.
This proves \eqref{rawidentity} for all starts.

For a fixed launch, reweight each $\mu_\pm$ by
$\prod_a K_X\one(x_a)$ and normalize. The normalizers agree by
\eqref{rawidentity}. Under these probabilities the normalized path laws
agree and the probabilities remain singular.
\end{proof}

\subsection{An explicit choice of functions}
Take a nonconstant smooth $u$ with $u(o)=0$ and
\[
                     g=(u,u^2,\ldots,u^m).
\]
Its image spans by the Vandermonde determinant. For $r<m$ the first
$r+1$ power sums $s_j$ of $r$ real numbers satisfy the nonzero polynomial
relation
\begin{equation}\label{newton}
 [z^{r+1}]\exp\left(\sum_{j=1}^{r+1}
                  (-1)^{j-1}s_j z^j/j\right)=0 .
\end{equation}
In fact the exponential agrees through order $r+1$ with the product of
the $r$ factors $1+u_a z$. The coefficient of $s_1^{r+1}$ in the relation
is $1/(r+1)!$. Replacing $s_j$ by the negatives of the tested coordinates
gives $d(S_g)\le r+1$. Conversely $S_g$ contains an invertible linear
image of $S_{r,m}$ by choosing $m$ independent values and padding with
$o$. Hence $d(S_g)=r+1$. For $r\ge m$, vary $m$ distinct values in the
interior of the interval $u(M)$ and pad with zeros. The Jacobian of the
first $m$ power sums is an invertible scaled Vandermonde matrix. Thus $S_g$
has interior and $d(S_g)=\infty$.

Here the exact number of particles is
$\min\{m,\max(1,\lceil1/\alpha\rceil-1)\}$.
For the launched lower bound in Theorem~\ref{main}, take $m=r+1$ and
$\max\{\alpha,1/(r+2)\}<\beta<1/(r+1)$ in Theorem~\ref{spatial}.
Use the reweighted laws there and extend their drifts by zero after time
one. This preserves regularity since the terminal function is one.
The extensions have the same observed law by the common free continuation.
Formula \eqref{recoverX} reads $X$ from the drift by evaluating at $m$
sites, so the field laws are mutually singular.

\lead{Analyticity on the circle.}
Choose $u(\vartheta)=\sin\vartheta$, with $o=0$. The same analyticity
argument will apply to the blocks below. If $g$ consists of trigonometric
polynomials and $a$ has a bounded holomorphic extension to a strip,
then $h(t,\cdot)$ is holomorphic there. Indeed use $Y_s=z+\sqrt2 B_{s-t}$
in \eqref{ibp}, with real standard Brownian $B$. The log weight is a
finite trigonometric sum in $z$ with random coefficients formed from
bounded terms and stochastic integrals with bounded brackets. On any
bounded substrip the supremum of the modulus of that sum has finite
exponential moments of every order, uniformly under the given bounds.
Thus the expectation is holomorphic by dominated integration.
The positive lower bound on the real line and uniform derivative bounds
on smaller strips give a common narrower zero-free strip. This proves
real analyticity of $2\nabla\log h$.

\section{Indistinguishable mixing environments}\label{sec:stationary}
We now prove the stationary part of Theorem~\ref{main}(iii).
Simply repeating the launched examples would be unjustified. The next
starting points depend on the preceding intervals and the normalizations
in Theorem~\ref{spatial} depend on those points. We use the identity
\emph{before} normalization and normalize from the infinite future.

\subsection{A common observed transition}
Retain $m=r+1$, $\beta$, $u$, $g$ and the mutually singular
$\mu_\pm$ in \eqref{rawidentity}. An interval has mark
$\xi=(\ell,X)$ with base measure $d\ell\,\mu_\pm(dX)$, $4\le\ell\le5$.
Write $g_*=(g,u^{m+1})$. Choose a smooth $\psi$ positive on $(1,2)$
and zero outside, and on $[0,\ell]$ use the cumulative coefficient
\[
 U_\xi(t)=\left(X\big(\min\{1,\max\{0,t-2\}\}\big),
                       \int_0^t\psi(s)\dd s\right).
\]
The last coordinate will locate the intervals from the drift. During
$[2,3]$ the random part is active. There is free heat evolution for at
least a unit of time at each end. Use \eqref{energy} with $(U_\xi,g_*)$,
and denote its path kernel and terminal operator by $K_\xi^{\rm path}$
and $K_\xi$.

For every fixed duration and starting tuple the two averages of the
product path kernel are equal. This follows by splitting at 2 and 3,
applying \eqref{rawidentity} given the positions at 2 and continuing
with the same free path kernels. Additivity of \eqref{ibp} justifies the
splitting. Moreover $K_\xi$ has a continuous volume kernel $k_\xi$ with
\begin{equation}\label{minor}
       0<c\le k_\xi(x,y)\le C,\qquad
       \sup_{\xi,x,y}|\nabla_x^i\nabla_y^j k_\xi(x,y)|<\infty
                  \quad(i,j\ge0).
\end{equation}
Indeed put a unit heat kernel on the left and right of the middle
operator. The middle total masses at every start are uniformly bounded
above by the exponential estimate after \eqref{ibp} and below by
Jensen's inequality. The free kernels have positive minimum and bounded
derivatives. This proves \eqref{minor}, with continuity also following
by dominated convergence.

On $M^r$ let $K$ be the common average of $K_\xi^{\otimes r}$ over marks
and durations. It has a positive continuous eigenfunction $H$ with
eigenvalue $\lambda>0$. To see this, normalize $Kf$ by its volume integral
on the convex set of continuous nonnegative $f$ with integral one.
The resulting continuous map has relatively compact range by
\eqref{minor} and Arzel\`a--Ascoli, so Schauder's fixed point theorem
applies. Its fixed point has positive minimum. Define the joint transition from a tuple $\mathbf x$ to a marked path
ending at $\mathbf y$ by
\begin{equation}\label{perron}
 d\ell\,\mu_\pm(dX)
    \left(\bigotimes_{a=1}^r K_\xi^{\rm path}(x_a,dY^a)\right)
                       \frac{H(\mathbf y)}{\lambda H(\mathbf x)} .
\end{equation}
The eigenvalue equation makes it a probability. Dropping $X$ leaves the
same transition including the duration and the entire tuple of paths
for either choice of sign. The joint transition of duration and endpoint
has density bounded below by some $c_0>0$ against $d\ell\,d\vol^r$.

The endpoint chain has a unique invariant probability by uniform
minorization and total variation contraction. Run the stationary
two-sided chain indexed by the integers, including the marks and path
segments of \eqref{perron}. Denote its law by $P^\circ_\pm$. The
boundary at the start of segment zero is provisionally at time zero.
Write $\xi_n=(\ell_n,X_n)$. The marginal law of each $X_n$ is equivalent
to $\mu_\pm$, by the strict bounds on the endpoint kernels and $H$.

\subsection{Giving time a stationary origin}
Concatenate the segments and move the origin into segment zero with the
usual stationary weighting. For bounded measurable observables $D$ of
the marked configuration and paths define
\begin{equation}\label{suspend}
       \E_\pm D=\frac{\E^\circ_\pm\int_0^{\ell_0}
                        D(\theta_s\omega)\dd s}{\E^\circ_\pm\ell_0},
\end{equation}
where $\theta_s$ puts the origin at time $s$. This is stationary. For
a further shift by $t>0$, the change in the numerator is the difference
between the expected integrals on $[\ell_0,\ell_0+t]$ and $[0,t]$, zero
by integer-index stationarity. The complete unmarked particle paths
have identical laws by the equality of the transitions after dropping
$X$.

We include a mixing argument to exclude any persistent phase variable.
Use as state at a real time the current entire marked segment with its
path tuple and its age. This is a stationary Markov process. Until the
segment ends the age increases deterministically, then \eqref{perron}
chooses the next segment from the endpoint. This follows from
\eqref{suspend}, since its weighting and choice of age use only the
current segment. From any state let $v\in[0,5]$ be the time remaining.
After the end and ten more complete segments, the joint law of the sum
of their ten lengths and the resulting starting tuple dominates
$c_0^{10}$ times the density of a sum of ten independent uniforms on
$[4,5]$ times volume. This follows by successive use of the lower bound
and integration over intermediate endpoints. The sum density is continuous
and strictly positive on $(40,50)$, by convolution. At time $48$ we
can therefore minorize the law of a fresh segment and its age $a$ for
$0<a<1$ by a common positive multiple of the law obtained using a volume
start, transition \eqref{perron} and uniform age. Indeed the required
sum is $48-v-a\in[42,48]$ and the segment cannot have ended by age one.
Thus the time-48 transition has uniform minorization. Iteration gives
uniform convergence to stationarity in total variation, also at intermediate
times by contraction. The Markov property gives mixing first for bounded
time windows separated by a growing gap and then for all events by
approximation. Every measurable translation-equivariant factor is
therefore mixing.

\subsection{Conditioning on the marks}
We show that the apparently coupled law \eqref{perron} really gives
independent particles given a single random drift. The order of the two
operations is important. Averaging the raw kernels first allowed us to
choose a common $r$-particle eigenfunction $H$. After conditioning on the
marks, $H$ occurs only at a remote terminal boundary. Forgetting that
boundary will turn the conditional kernels back into products.

For any sequence of marks let
\[
 h_n=\lim_{L\to\infty}
       \frac{K_{\xi_n}\cdots K_{\xi_{n+L-1}}\one}
                 {(K_{\xi_n}\cdots K_{\xi_{n+L-1}}\one)(o)} .
\]
Here and below the index denotes a segment boundary. The limit exists
uniformly in space, has uniform positive upper and lower bounds, and
\begin{equation}\label{relate}
                   K_{\xi_n}h_{n+1}=c_n h_n,\qquad c_n>0 .
\end{equation}
To prove this, for a kernel satisfying \eqref{minor} and $g>0$ the ratio
$K_\xi f/K_\xi g$ is the average of $f/g$ against rows dominating
$(c/C)g\,d\vol/\int g\,d\vol$. Its oscillation is at most
$(1-c/C)\osc(f/g)$ and its range lies between the old extremes.
Compare products of length $L$ and $L'>L$ by normalizing the extra tail
at $o$. That tail has values between $c/C$ and $C/c$. The first $L$
operators reduce the oscillation of its ratio to the product with terminal
one geometrically. Division by the ratio at $o$ proves the uniform Cauchy
claim. Passing to the limit gives \eqref{relate}. The first operator
then gives uniform smooth bounds of all orders by \eqref{minor}.

Work first with the integer-index law. Given all the past up to boundary
$n$, including the current tuple $\mathbf x$, and the next $L$ marks,
the conditional law on that first segment is the product path kernel
multiplied by
\begin{equation}\label{conditional}
 \frac{G_{n+1,L}(\mathbf y)}
      {K_{\xi_n}^{\otimes r}G_{n+1,L}(\mathbf x)},\qquad
 G_{n+1,L}=K_{\xi_{n+1}}^{\otimes r}\cdots
                          K_{\xi_{n+L-1}}^{\otimes r} H .
\end{equation}
The formula follows by multiplying \eqref{perron}, cancelling the
intermediate $H$ factors and integrating future paths. It is a version
of conditioning because the finite list of marks has a positive density
relative to the base product measure given the past. The same oscillation
argument on $M^r$ with bounds $c^r,C^r$ shows that replacing terminal
$H$ by one in $G_{n+1,L}$ changes the normalized expression by a relative
error tending uniformly to zero. Indeed the ratio has oscillation at most
$(1-c^r/C^r)^{L-1}\osc H$ and minimum at least $\min H$. With terminal
one the message is a tensor product. The conditional laws therefore
converge to
\begin{equation}\label{product}
 \bigotimes_{a=1}^r\left(
         K_{\xi_n}^{\rm path}(x_a,dY^a)
                  \frac{h_{n+1}(Y^a_{\ell_n})}{K_{\xi_n}h_{n+1}(x_a)}
                     \right) .
\end{equation}
By increasing-sigma-field martingale convergence, tested on a countable
determining family of segment events, this is the conditional law given
all marks and the past. This holds simultaneously at all integer
boundaries. The weighting and age choice in \eqref{suspend} depend only on
marks and an auxiliary uniform variable, so given the marked partition
the same conditional assertion holds there too.

On segment $n$ use Lemma~\ref{norm} with $U_{\xi_n},g_*$ and terminal
function $h_{n+1}$ to define the drift $b$. At the right boundary its
value is $2\nabla\log h_{n+1}$, and the next left value is the same by
\eqref{relate}. The same holds for all spatial derivatives. The bounds of
that lemma give the class $\cD_\beta$ uniformly, also across boundaries
by splitting an increment there. On the circle the terminal functions
have uniform holomorphic bounds on any fixed bounded strip by the unit
heat kernel at the left in \eqref{relate}, using its exponentially
decaying Fourier coefficients and the uniform normalizations. Thus the
analyticity argument after \eqref{newton} applies.

Given the marked partition, \eqref{product} and Lemma~\ref{norm} give
product diffusion transitions on the whole line. Indeed the conditional
finite products from each boundary are obtained by iteration, and within
segments the normalized kernels have the stated Markov transitions.
By uniqueness from Lemma~\ref{forget}, the conditional law is the
product of the entrance laws for this $b$. It depends on the partition
only through $b$, hence is still that product given $b$ alone.

\subsection{The fields really differ}
The construction of $b$ from marked segments commutes with translations,
so both laws are stationary mixing. To check singularity, compute
\eqref{Z} on the line with integrals based at zero, allowing negative
times. By \eqref{recoverX} and additivity, the increments on every
segment are the increments of $U_{\xi_n}\cdot g_*$. Evaluate at $m+1$
sites giving an invertible matrix. The derivative of the last recovered
coordinate is positive exactly on the intervals $(s_n+1,s_n+2)$ where
$s_n$ are the segment starts. This identifies those starts, after which
the other coordinates give $X_n$ by increments on $[s_n+2,s_n+3]$.
These operations are Borel, using difference quotients and rational
tests on the open positivity intervals. The block containing zero has
$X$ in a fixed full $\mu_+$-measure set of zero $\mu_-$-measure under
the plus construction, and outside it under the minus construction.
Length weighting preserves this assertion. The laws of the fields are
mutually singular, even though their full observed path laws coincide.
Theorem~\ref{main}(ii) for path data at exponent $\beta$ distinguishes
them with one additional particle. This completes part (iii).

\section{Recognizing a manifold through a crowd}\label{sec:geometry}
We first assume that the law of the single continuous process $S$ in
\eqref{coin} is known. Section~\ref{sec:bits} will recover it from bits.
Write $\Gamma(a,b)=\ip{\nabla a}{\nabla b}$, and define the functions
\begin{equation}\label{coordinates}
     F_0=f,\qquad F_{j+1}=\Gamma(f,F_j),\qquad
     F=(F_0,F_1,\ldots).
\end{equation}
Use the product topology for countably many real coordinates. A point is
called regular here if $df$ does not vanish there.

\subsection{The generic condition}
Use the following class of sensors.
\begin{enumerate}[label=\textup{(G\arabic*)}]
\item $f$ is Morse and the values at its distinct critical points
are linearly independent over the rationals.
\item For any finite list of distinct regular points $z_i$, the vectors
$F(z_i)$ have no nonzero integer linear combination vanishing in
coordinates $1,2,\ldots$.
\item For any finite list of distinct regular points $z_i$,
$\sum_i dF(z_i)v_i=0$ with $v_i\in T_{z_i}M$ implies all $v_i=0$.
\end{enumerate}
At a critical point $F_j=0$ for $j\ge1$ and $dF_j=0$ for all $j$,
by induction in \eqref{coordinates}. Thus (G1)--(G2) imply unique
representation of each finite sum of $F$ values by its multiset.
In particular $F$ is an embedding as a compact topological space and an
immersion on the regular set.

\begin{lemma}\label{generic}
The class \textup{(G1)--(G3)} is residual in $C^\infty(M,(0,1))$.
\end{lemma}
\begin{proof}
We give details of the transversality used here. For any fixed list
length and jet order $q$, finitely many smooth perturbations suffice
to vary the jets at every tuple of distinct points independently.
Embed the compact manifold smoothly in Euclidean space by Whitney's
theorem. At any point suitable ambient linear coordinates are local
coordinates on $M$, so polynomials of degree at most $q$ realize its
jets. At a given tuple choose a linear functional with distinct values.
Univariate Hermite interpolation in that functional supplies a polynomial
equal to one to order $q$ at one point and zero to order $q$ at the
others, of degree at most $(q+1)$ times the list length minus one.
Multiplying by the local polynomial gives the claim using the fixed
space of ambient polynomials up to the resulting degree bound.

In such a perturbation family suppose a smooth vector of $D$ tests is
submersive in the perturbations on the specified open domain in parameters
and configurations, of configuration dimension $n<D$. The zero locus
there is a manifold of dimension strictly less than the parameter
dimension, so its projection has Lebesgue measure zero by Sard's theorem.
Arbitrarily small perturbations thus avoid the zeros. To obtain open
dense conditions, restrict potential bad configurations to compact ones
with mutual distances at least $1/j$, and when regularity is required,
$|df|\ge 1/j$ at the indicated points. These closed inequalities and
compactness make the avoidance condition open in $f$. Take the countable
intersection over $j$, tuple sizes and integer tests. The perturbations
can stay in $(0,1)$ by compactness.

Morse functions are open dense by the Morse theorem on generic functions
(equivalently transversality of the first jet to the zero differential).
For an integer relation among critical values at $l$ distinct points
use the $ld$ first differential tests and the one value relation,
independent in the jets. This proves (G1), working in local frames.

At a regular point put $p=\nabla f$. We have $F_1=|p|^2$, and for $a\ge2$
the term of top order in $F_a$ is
$2\nabla^a f(p,\ldots,p)$, all other terms involving lower derivatives.
This follows by differentiating once along $p$ at each step. In local
coordinates one may equally take the symmetric top partial derivatives,
putting the connection terms in lower orders. For a nontrivial integer
relation at $l$ distinct regular points, test its coordinates
$1,\ldots,ld+1$. At a point with nonzero coefficient, variation of the
first derivative along $p$ and then of each successive highest derivative
is triangular with nonzero diagonal. The tests are submersive, giving
(G2).

For (G3) take a unit tuple of tangent vectors, $\sum|v_i|^2=1$, over
the $l$ distinct points. The configuration dimension is $2ld-1$.
Use coordinates $1,\ldots,2ld$ of the claimed zero vector. At a point
with $v_i\ne0$, the top variation of $dF_a(v_i)$ for $a\ge1$ is
$2\nabla^{a+1} f(p,\ldots,p,v_i)$ in the top jet. The functional on
symmetric tensors is nonzero since a covector can be nonzero on both
$p$ and $v_i$. Triangularity gives submersivity again, proving (G3).
\end{proof}

\subsection{Counting without the labels}
For a function $a$ on $M$ write $\bar a(\mathbf z)=r^{-1}\sum_i a(z_i)$.
On the product manifold
$\Gamma_{M^r}(\bar a,\bar b)=r^{-1}\overline{\Gamma(a,b)}$.
For smooth functions of the particle tuple the quadratic covariation
satisfies
\begin{equation}\label{bracket}
            \tfrac12\,\frac{d}{dt}[a(Y),b(Y)]_t
                                   =\Gamma_{M^r}(a,b)(Y_t).
\end{equation}
This holds conditionally on the drift and hence under the mixed law.
The right side is continuous. These operations determine joint process
laws from those of the arguments. On every compact interval the
realized covariation sums converge uniformly in probability to the
bracket, and ordinary difference quotients recover its continuous
derivative, one-sided at endpoints. At each finite stage the limiting
joint law is uniquely specified, and consistency gives the whole list.

Starting with $S$, iterate the operation \eqref{bracket} with $S$ as
the first argument. This recovers the processes $B_j=r^{-j}\bar F_j(Y)$
even before $r$ is known. It also recovers the matrix of pairwise
half-bracket derivatives of the $B_j$. At a tuple having $l$ distinct
regular positions the rank of that matrix is $ld$, counting the rank
as the supremum of finite submatrix ranks. In fact it is a Gram matrix
of the differentials. Each distinct regular point contributes a
$d$-dimensional image in the differential of the summed coordinate map.
The images are independent by (G3), multiplicity does not change their
span, and critical points contribute zero. The nonzero scaling of
individual rows by powers of $r$ does not affect rank.

At any fixed positive time the joint support of the coordinates and
matrix is their entire compact image on $M^r$. The particle tuple has
full support by equivalence to Brownian motion over positive time for
each drift and each start. In particular support includes tuples with
coincidences, whether or not the process ever visits them. The smallest
positive rank on this support is $d$ and the largest is $rd$. This
determines both integers. Rescaling now gives the summed coordinates
$\sum_i F_j(z_i)$ and their product-manifold Gram matrix
$\sum_i\Gamma(F_j,F_k)(z_i)$ on that same support.

\subsection{Finding the diagonal}
The rank-zero coordinate set consists of all $r$-fold sums of the finite
set $C$ of critical value vectors $(f(z),0,0,\ldots)$. Each multiset sum
is unique by (G1). To recover $C$, observe that the smallest first
coordinate sum is $r$ times its smallest member. Given the first few
members, delete all sums made exclusively from them. The smallest
remaining first coordinate is the next member plus $r-1$ times the
smallest. Iterate until the sums are exhausted.

Let $G$ denote the unknown set of vectors $F(z)$ at regular points.
The coordinates at rank $d$ are exactly
\begin{equation}\label{layers}
                   \bigcup_{j=1}^r\big(jG+C_{r-j}\big),
\end{equation}
where $jG$ denotes scalar multiplication and $C_a$ denotes sums of
$a$ critical value vectors, $C_0=\{0\}$. We claim this determines $G$
among admissible models. If $r=1$ the claim is immediate. Otherwise
suppose $v\in G\setminus G'$ for two candidates. In the second model
$rv=jv'+c$ with $v'\in G'$, $c\in C_{r-j}$, $j<r$. If $v'$ belonged
to $G$ this would contradict unique representation in the first model.
Hence $v'\in G'\setminus G$. But coordinate $1$ of $v'$ is at least
$r/(r-1)$ times that of $v$, which is positive since $F_1=|\nabla f|^2$.
Alternation contradicts boundedness. Interchanging the roles proves the
claim. Thus the compact single-point image $G\cup C$ is known, and at
the tuple with all entries equal to $z$ the Gram matrix divided by $r$
gives $\Gamma(F_i,F_j)(z)$.

The common image identifies the manifolds homeomorphically, preserving
$f$ and the regular sets. At a regular point choose $d$ coordinates
with invertible Gram matrix. They are local coordinates in both models
with the same inverse metric matrix, namely their Gram matrix. This gives
a Riemannian isometry on the regular set. For $d\ge2$ the intrinsic distance there equals ambient
distance between regular points. A minimizing geodesic can be detoured
around the finitely many removed points on small coordinate spheres
at arbitrarily small total extra cost, by local metric comparison.
For $d=1$ lengths of the open regular arcs are preserved, hence also of
their closures by taking limits along them. Subdivision at the finitely
many critical points therefore preserves lengths of minimizing arcs
in both directions. In either case the homeomorphism preserves distances
everywhere by continuity and is a smooth isometry by Myers--Steenrod.

\subsection{Why labels can be restored even after collisions}
By (G1)--(G2) the map from unordered $r$-tuples to the summed coordinates
is a continuous injection of a compact space and has continuous inverse
on its image. We now know the law of the unordered path, including the
initial multiset. In a launch choose the same ordering of that multiset
for each candidate. In stationary operation condition on the initial
multiset and put the positions in a fixed Borel order, permuting the
paths accordingly. Given $b$ and these positions the future law is the
product of the launched laws. This follows from conditional independence
and identical entrance laws. Ties can be broken by the old indices.
Restoring an independent uniform permutation restores the original
exchangeable law.

It remains to show that for fixed ordered starts, the unordered path law
determines the labelled path law for an arbitrary mixture. Work on
$[0,T]$ with reference law the independent Brownian motions from the ordered
starts. Each conditional product likelihood in \eqref{girs} is measurable,
up to completion, with respect to the unordered paths. We prove this
for the only delicate part, its martingale integral.

Let $U_j(\mathbf z)=\sum_i F_j(z_i)$. Under the reference law
\[
 N^j_t=U_j(Y_t)-U_j(Y_0)-\int_0^t\sum_i\Delta F_j(Y_s^i)\dd s
\]
is an observable continuous martingale. For fixed deterministic $b$ the
covector $\omega_t$ on $M^r$ with components $b(t,z_i)^\flat$ is
equivariant under permutations. Wherever some $rd$ of the $dU_j$
are a basis, express $\omega_t$ in the first such basis from a countable
enumeration. The choice and coefficients are Borel and permutation
invariant, by solving with the Gram matrix and the inner products with
$\omega_t$. A basis exists at every tuple of distinct regular positions
by (G3). The excluded tuples occupy zero Lebesgue time almost surely by
the positive-time Brownian densities and Fubini, also in dimension one.

Retain just the first $n$ bases in the enumeration and use the selected
expansion only where all its coefficients are at most $n$ in modulus,
putting zero elsewhere. Integrating this form against the Brownian
martingale part is a finite sum of integrals against $N^j$ with bounded
predictable coefficients observable from the unordered paths. Indeed
Borel functions of time and the continuous adapted unordered process
are predictable, and the $N^j$ remain martingales in that smaller
filtration. The approximating covectors are either exactly $\omega_t$
or zero. By the It\^o isometry and domination the integrals converge in
$L^2$ to the required martingale integral. This proves measurability
without assigning names when two particles meet.

The remaining log likelihood term $-\tfrac14\int\sum_i|b(t,Y_t^i)|^2dt$
is symmetric as well. Mixtures preserve the measurability, for example
by Bochner integration in the closed $L^1$ subspace of unordered-path
functions, using the $L^1$ continuity after \eqref{girs}. Two such
densities with identical restrictions to that sigma field agree.
Apply this for each integer horizon and, in the stationary case, for
almost every initial multiset. This proves the labelled path assertion
from the law of $S$.

\section{What survives erasing the clock}\label{sec:bits}
\begin{lemma}\label{poisson}
For any random continuous $[0,1]$-valued signal $S$ on the half-line,
the law of the bits in \eqref{coin} determines the law of $S$.
\end{lemma}
\begin{proof}
Choose increasing positive indices $n_1,\ldots,n_l$, put $n_0=0$ and
$m_j=n_j-n_{j-1}$. The probability that all selected bits are one is
the integral of the bounded continuous function
\[
 G(u)=\E\prod_{j=1}^l S(u_1+\cdots+u_j)
\]
on the positive orthant against
$\prod_{j=1}^l e^{-u_j}u_j^{m_j-1}du_j/(m_j-1)!$, by independence and
the gamma laws of the successive gaps. All positive integer lists
$(m_1,\ldots,m_l)$ are possible. To see why these integrals determine $G$, observe that
the Laplace transform of a bounded difference is analytic when the real
parts of all arguments are positive, and all derivatives at $(1,\ldots,1)$
vanish. It vanishes everywhere there by analytic continuation, so Fourier
uniqueness after exponential damping gives equality almost everywhere.
Continuity extends this to all nonnegative gaps. Allowing zero gaps
gives all powers at repeated times. The compact moment problem gives
all finite-dimensional laws, which determine the continuous process.
\end{proof}

We prove the claim for a single string, taking care that ergodicity under
real translations need not imply ergodicity of a fixed discrete time step.
First the stationary joint process of $b$ and its particles is ergodic.
Indeed condition on $b$. For bounded functions $D,E$ of the field and
paths in finite windows, the difference
\[
 \E[D(E\circ\theta_t)\mid b]
       -\E[D\mid b]\,\E[E\circ\theta_t\mid b]
\]
tends uniformly in $b$ to zero as the windows separate, by conditioning
at the first window's end and using Lemma~\ref{forget} for the product
transitions over the gap. The second conditional factor is
$\E[E\mid b]\circ\theta_t$ by translation covariance. Taking Ces\`aro
averages and using the mean ergodic theorem on the field gives the
product of the means. Approximation in $L^2$ by bounded window
functions proves the same assertion for arbitrary $L^2$ functions,
which implies ergodicity.

Consider now the state consisting of the entire two-sided sample seen
from a Poisson tick. Its successive states form a stationary Markov
chain on the sample space with transition operator
\[
            Pf(\omega)=\int_0^\infty e^{-s} f(\theta_s\omega)\dd s.
\]
The first positive tick has the stationary distribution by independence.
For $Pf=f$ in $L^2$, stationarity gives
\[
 \int_0^\infty e^{-s}\|f\circ\theta_s-f\|_2^2\,ds=0 .
\]
Thus $f$ is invariant in $L^2$ under almost all positive shifts, hence
under all shifts by taking differences of two shifts from this full
measure set. Ergodicity makes it constant. Adjoin an independent fresh
uniform variable to each state to toss the coin. A fixed function for
this augmented transition must be independent of that variable since
the transition averages it out, so is again constant.

For completeness, a shift-invariant event of the one-sided stationary
chain has conditional probability given the states up to index $n$ equal
to a function of state $n$ alone, the same function for all $n$, by
invariance and the Markov property. This function is fixed by the
transition and hence constant. Martingale convergence shows the event
has probability zero or one. Thus the bit process, a factor of the
augmented chain, is stationary ergodic. Birkhoff's theorem for the
countably many finite word indicators recovers all cylinder probabilities
simultaneously from a single string. Lemma~\ref{poisson} and
Section~\ref{sec:geometry} now complete Theorem~\ref{main}.

\begin{cor}[Starting the recorder out of equilibrium]\label{noneq}
If the field is stationary ergodic and the particles instead start at
any prescribed tuple at time zero, the same limiting word frequencies
almost surely recover the stationary string law. In the regime
$(r+1)\alpha<1$ there are two mutually singular stationary mixing field
laws such that for every prescribed tuple the corresponding launched
continuous $r$-path laws on $[0,\infty)$ are mutually absolutely
continuous. Thus no almost sure distinction of these field laws from
one such record is possible, even with all positions and times.
\end{cor}
\begin{proof}
For each $b$ the distribution of the tuple at time one from any
initialization is equivalent to volume, by Girsanov and strict positivity
of the product heat kernel. Hence the laws of the paths from time one
onward for either initialization are equivalent for the same environment
law, by conditioning on $b$ and that tuple. The assertion about frequencies
follows by adjoining the independent sampling randomness and discarding
finitely many bits.

For the two stationary laws in Section~\ref{sec:stationary}, the path
law from time one in equilibrium is identical. For each sign, the
launched full path law is equivalent to the following extension of its
launched tail law obtained by attaching free Brownian bridges on $[0,1]$ from the
prescribed tuple to the tuple at time one. Indeed, given $b$ and that
tuple the initial segment is independent of the subsequent path and
its law is equivalent to the Brownian bridge law, by disintegration of
the strictly positive finite-time likelihood. The null sets in the
endpoint may depend on $b$ and are null under the conditional endpoint
law, which suffices by integration. The two launched tail laws are
equivalent by the first paragraph. Attaching the same bridge kernel
preserves equivalence. This proves the claim.
\end{proof}

\subsection{A single measurable rule for unknown manifolds}\label{sec:decode}
We make the sense of recovery precise beyond pairwise identifiability.
The coordinates
\eqref{coordinates} give the following intrinsic description of a model.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item $r$ and the compact image $F(M)$, with its distance specified by
the compact graph of $(F(x),F(y))\mapsto d_M(x,y)$. The sensor is
coordinate zero.
\item The probability law of the sequence of compact graphs
\begin{equation}\label{code}
 \left\{\left(t,F(x),\left(dF_j(x)b(t,x)\right)_{j\ge0}\right):
                 |t|\le n,\ x\in M\right\},\qquad n=1,2,\ldots .
\end{equation}
\end{enumerate}
This is a description up to isometry. The distance graph determines the
Riemannian manifold up to smooth isometry by Myers--Steenrod. On a fixed
representative the graph map from fields is continuous and injective,
by (G3) on the dense regular set and continuity at the remaining points.
Lusin--Souslin gives its measurable inverse there. We use the standard
Borel spaces of compact subsets of Polish spaces, with the Hausdorff
metric for a bounded compatible complete metric, and of probability
measures on Polish spaces.

\begin{prop}\label{decode}
There is a single Borel map of infinite binary strings to descriptions
of this form, allowed a default output on exceptional strings, which is
almost surely correct for every stationary ergodic model in
Theorem~\ref{main} with $(r+1)\alpha\ge1$. It needs none of $r,d,\alpha$
or the bounds as inputs.
\end{prop}
\begin{proof}
We give the measurability details because the sensor and the underlying
space both vary. There are only countably many diffeomorphism types
to parametrize. Here is one verification. Embed each compact manifold
in a Euclidean space and group by ambient and intrinsic dimensions
and a positive lower bound $1/j$ for a tubular radius on which nearest
point projection is smooth. Such a radius exists by compactness.
Represent each embedded manifold by its compact graph of points and
tangent planes in the product with the Grassmannian. Near any one such
graph in the Hausdorff topology, projection of the nearby manifold onto
the fixed one is a local diffeomorphism, by continuity of the fixed
projection differential and closeness of tangent planes. It is a finite
covering by compactness and connectedness. Conversely nearest projection
to the nearby manifold exists on the fixed one by the common radius.
The composition on the fixed manifold is homotopic to the identity by
projecting the straight segments to the nearby points back to the fixed
manifold. Thus the covering induces a surjection on fundamental groups
and has one sheet. Diffeomorphism classes are therefore open within
each group, and there are only countably many by second countability.

On representatives take parameters $r$, smooth metric, sensor and a law
of $(A,\phi)$ satisfying \eqref{hodge}--\eqref{holder} at exponent
$1/(r+1)$ with a fixed basepoint on each representative. Require
stationarity only, which is Borel by invariance under rational translations
and continuity. These form a standard Borel parameter space. The
bounds are countable conditions, using for each norm an integer bound
holding with probability one. The sensor conditions are Borel by
the compact exhaustion in Lemma~\ref{generic}, using all successive
finite coordinate lists for tests of infinite equalities. More explicitly,
on each compact configuration domain, if no common zero exists, some
finite initial list already has no common zero by nested compactness.
Background metrics can be used to normalize the tangent tuples.
The description above is Borel in the parameters by continuous dependence
of the coordinates and the distance on the smooth data and Borel
integration of probability kernels.

The stationary string law is Borel as well. For a fixed finite time window
and fixed starting point, the diffusion law varies weakly continuously
under smooth metric convergence and local uniform smooth spatial
convergence of the time-dependent drift. To check this, embed the fixed
manifold in Euclidean space and apply the generator to the coordinate
functions and their products. Drift and bracket densities are uniformly
bounded along a convergent sequence, yielding fourth moments of increments
bounded by $C|t-s|^2$ on the window by the martingale moment inequality.
Tightness follows, and every limit solves the limiting martingale problem
by testing smooth functions and bounded continuous functions of earlier
positions. Uniqueness follows from smooth spatial ellipticity on the
compact manifold, or from Brownian uniqueness and Girsanov. Products
give the same conclusion for the tuple. Now take the pointwise limit
from earlier integer launch times by Lemma~\ref{forget}, integrate against
the field law, and integrate the continuous sensor products at the
random times, exhausting the positive time axis by bounded windows.
These operations give Borel cylinder probabilities.

Write $D$ for the map from parameters to string laws and $C$ for the map
to descriptions. The preceding identification argument for laws used no
ergodicity, so $C$ is constant on fibers of $D$. For any member $U$ of
a countable separating base of the target, $D(C^{-1}U)$ and
$D(C^{-1}U^c)$ are disjoint analytic sets. The Lusin separation theorem
gives a Borel set separating them. Taking all membership bits of these
separators and inverting the Borel injection of the target into bit
sequences by Lusin--Souslin gives a Borel function recovering $C$ from
$D$ on its range, with an arbitrary default elsewhere. Finally, the
limits of the word frequencies give the string law by a Borel map
(the cylinder probability embedding has Borel inverse). Composing proves
the assertion.
\end{proof}

\section{A free Brownian path with any information rate}\label{sec:free}
The distinction between identifying a law and learning about a
realization is especially sharp at the first threshold. We use natural
logarithms for mutual information.

\begin{thm}\label{free}
On the fixed unit circle $\R/(2\pi\mathbb Z)$, for every $R>0$ there is
a stationary mixing, spatially rotation-invariant law of nonzero gradient
drifts, real analytic in space, such that
\begin{enumerate}[label=\textup{(\alph*)}]
\item in equilibrium a single particle has exactly the law of stationary
Brownian motion of generator $\Delta$ on the entire real line,
\item for some finite deterministic $C_j$, the bounds \eqref{bound} hold
and for $0<h\le1$,
\[
       \sup_t\|b(t+h)-b(t)\|_{C^j}\le C_j\sqrt{h\log(e/h)}
                         \qquad(j\ge0),
\]
\item for every $T>0$ its mutual information with the entire field is
\[
         I(b;Y_{[0,T]})=I(b;Y_0)+RT,\qquad I(b;Y_0)<\infty .
\]
\end{enumerate}
Two particles identify the field law in this class by Theorem~\ref{main},
even from the single generic bit string. At $r=1$, replacing the displayed
modulus by $C_j\sqrt h$ would force the field to be zero if \textup{(a)}
holds.
\end{thm}

\begin{proof}
\emph{A random interval of forcing.}
Put $\omega(h)=\sqrt{h\log(e/h)}$ for $0<h\le1$ and $\omega(0)=0$.
Let $B$ be a real standard Brownian motion on $[0,1]$. Stop at the
infimum of the times $t$ for which some $s<t$ satisfies
$|B_t-B_s|>4\omega(t-s)$, capped at 1, calling the result $\tau$.
This is a stopping time in the usual filtration by testing strict
violations at rational pairs before any fixed time and using right
continuity. L\'evy's uniform modulus theorem gives $\tau>0$ almost surely,
since the limiting upper ratio for small increments is $\sqrt2$.
Continuity gives the bound through the stopping time, and monotonicity
of $\omega$ gives it also for the stopped path. For $0\le a\le1$ set
\[
          M_t=a B_{t\wedge\tau},\qquad
          X(t)=(M_t,\tfrac12 a^2(t\wedge\tau)).
\]
The second coordinate is half the quadratic variation of the first.
For every bounded deterministic step function $p$, the exponential
martingale identity gives
\begin{equation}\label{freeexp}
          \E\exp\left(-\int p\dd M
                    -\tfrac12\int p^2\dd [M]\right)=1 .
\end{equation}
Only bounded integrands against Brownian motion up to a bounded time
are used here.

Independently choose a uniform angle $\zeta$ and use the spatial
functions $g=(u,u^2)$, $u(x)=\sin(x-\zeta)$. In \eqref{energy} there
is no need for these functions to vanish at the basepoint. In this case
\eqref{recoverX} simply reads $Z_b=F-F(\cdot,o)$. For each fixed
$\zeta$ and start, the average of the raw path kernel is exactly
Wiener measure. Indeed take $p$ equal to the successive left endpoint
values of $u$ along a fixed path in \eqref{freeexp}, then pass to the
limit in product $L^1$ exactly as in the proof of \eqref{rawidentity}.

\emph{Stationarity and the modulus.}
Apply the construction of Section~\ref{sec:stationary} with $r=1$,
the same random durations, these independent base marks $(B,\zeta)$
and this random potential active on $[2,3]$ only. Omit the locating
coordinate entirely. A comparison law is the zero potential. The common
averaged terminal operator is the uniform average of the heat operators
at the chosen durations, so $H=1$ and $\lambda=1$ in \eqref{perron}.
The unmarked transition is exactly a uniform duration and free Brownian
motion on that duration. The invariant endpoint distribution is volume.
Consequently \eqref{suspend} gives stationary Brownian motion. Conditional
on the partition the unmarked path has the same stationary Brownian law
by the heat semigroup property. The minorization and conditioning arguments
of Section~\ref{sec:stationary} apply without a locating coordinate,
since the conditional product law depends only on $b$.
Rotation invariance follows by simultaneous rotation of every path and
angle in the construction. The normalization at $o$ of the future
functions only changes a scalar, immaterial to the drift.

The proof of Lemma~\ref{norm} gives the claimed modulus directly,
since $\log v$ is uniformly Lipschitz in time in each $C^j$ and the
rough part is $F$. The finite number of pieces crossed by any increment
of length at most one changes only the constant. The analytic extension
argument at the end of Section~\ref{sec:polymer} applies with bounds
uniform in the angle. When $a>0$, on each active interval
$u-u(o),u^2-u(o)^2$ are linearly independent and $[M]_1>0$ almost
surely. Thus the invariant has nonzero increments, so the drift cannot
be identically zero on the interval. This holds also under the stationary
weighting, since the mark marginals at boundaries are equivalent to the
base measure.

\emph{The information rate.}
For any such field the position at zero given $b$ has a density with
uniformly bounded $L^2$ norm. Indeed over the preceding unit interval
Cauchy--Schwarz, the uniform Brownian second moment bound for \eqref{girs}
and the free heat kernel upper bound give
$|\E[w(Y_0)\mid b]|\le C\|w\|_{L^2(\vol)}$.
This implies finite relative entropy with respect to volume and hence
finite $I(b;Y_0)$. By the chain rule for relative entropy, since the
observed path law is free Brownian motion, conditional Girsanov gives
\begin{equation}\label{rate}
 I(b;Y_{[0,T]})-I(b;Y_0)
     =\tfrac14\E\int_0^T |b(t,Y_t)|^2\dd t
     =T\,R(a),\qquad R(a)=\tfrac14\E|b(0,Y_0)|^2 .
\end{equation}
Indeed the log likelihood under the conditional drifted law is a
mean-zero martingale plus the displayed energy. The factor $1/4$ comes
from diffusivity one. For $a>0$ the rate is positive. Otherwise by
stationarity the energy integral would vanish on every bounded interval.
Given $b$, every time marginal is equivalent to volume by unit-time
Girsanov. Continuity would force $b$ identically zero almost surely.

We justify continuity of $R(a)$, including at zero. In the boundary
description use \eqref{suspend} to average the energy over segment zero.
Replace its future function $h_1$ by the normalized product of the next
$L$ kernels applied to one. The error in supremum norm tends to zero
geometrically uniformly in $a$ by the ratio argument leading to
\eqref{relate}, with common constants by the stopped bound. It tends
to zero in each fixed spatial norm by applying the first smooth kernel
to the shorter tail and using \eqref{minor} and the lower bounds on
normalizers. Lemma~\ref{norm}, or its linear equation applied to the
difference of terminal data, then gives uniform convergence of the
drifts on segment zero. For fixed $L$ the expectation is continuous in
$a$. Indeed start from volume, the common base marks and free paths
for these finitely many segments. The joint density is the product of
their raw weights by \eqref{perron}. Each log weight is polynomial in
$a$ by \eqref{ibp}, and the products have bounded second moments
uniformly in $a$ by successive conditioning. The finite future functions
and the drift are continuous in $a$ by Lemma~\ref{norm}, with fixed
marks and durations. Uniform integrability proves the assertion, and
the mean duration is constant. Thus $R$ is continuous with $R(0)=0$
and $R(1)>0$.

\emph{Changing the scale on the same circle.}
For an integer $n\ge1$ form the drift
\[
                          b_n(t,x)=n b(n^2t,nx).
\]
It remains a gradient and satisfies the same type of bounds, with
constants allowed to depend on $n$. Its law is stationary mixing by
time scaling and passage to a factor, and is rotation invariant.
Project its equilibrium particle by $x\mapsto nx$ and change time back
by $n^2$. Given $b$, the resulting transitions are those for $b$ by
the generator formula, and the entrance law is unique. Thus the
projected motion before changing time back has the law of free Brownian
motion run at speed $n^2$. The lift has the law of ordinary stationary
Brownian motion. To see this, the conditional particle law for $b_n$
is invariant under all deck rotations by uniqueness. On any finite
interval the projection and initial sheet determine the continuous
lift uniquely, and sheet rotations make the conditional initial sheet
uniform given the projection. The same is true for free stationary
Brownian motion and its projection, proving equality of path laws.
Formula \eqref{rate} now gives rate $n^2R(a)$. Choose $n$ large enough
and then $a$ by the intermediate value theorem.

Finally the modulus in (b) implies every exponent $\beta<1/2$, so two
particles suffice. The pure square-root bound for $b$ in every spatial
norm implies \eqref{holder} with $\alpha=1/2$ by the continuous elliptic
projection in \eqref{hodge}. Comparison with zero drift in
Theorem~\ref{main} proves the last assertion.
\end{proof}

\lead{Why the initialization in Theorem~\ref{free} is essential.}
Suppose a stationary field satisfying the continuity and spatial bounds
of Section~\ref{sec:model} is sampled independently of the initial
position, and from every prescribed point the averaged path law is free.
For any smooth arc $\gamma$ compress its traversal into $[0,T]$. By
Lemma~\ref{trap} the expected exponential action is one. Let $T\downarrow0$
and use bounded convergence to obtain
\[
          \E\exp\left(\tfrac12\int_\gamma b(0)^\flat\right)=1 .
\]
The reversed arc gives the same identity with opposite sign under the
same field law. Since $\cosh z\ge1$ with equality only at zero, the
integral vanishes almost surely. Use countably many coordinate segments
and continuity to get $b(0)=0$ almost surely. Stationarity and continuity
give $b=0$. In the rotation-invariant example even one prescribed point
would imply all points by symmetry. The distinction is that the
equilibrium position carries information about the field before recording
begins.

\section{Relation to earlier work}\label{sec:prior}
\lead{Trajectory inversion.}
Adelman and Enriquez \cite{AE} studied what one trajectory of a walk in
an i.i.d.\ environment reveals about its law. Gross \cite{Gross} studied
the reconstruction of scenery on a torus using Brownian motion with
drift. On a flat torus, D'Ambrosio \cite[Theorem~1]{DA} recovers the joint law of the solenoidal projection and one tracer from its path law.
That result uses a finite interval, a fixed initial law and bounded drifts measurable in time.
It gives the full drift law for incompressible fields.
We adapt its circulation argument to smooth spatial fields on manifolds and include the details here.
Circulation vanishes in our gradient examples. To identify this part we use simultaneous observations and the infinite future.

Le Jan and Raimond \cite{LJR,LJRc} study stochastic flows through compatible Feller semigroups at all particle orders.
We fix one order. Our particles share a time-dependent field, so averaging over that field need not give a Markov process.

\lead{Which tests suffice?}
For diffuse nonnegative random measures, one fixed positive Laplace parameter suffices when the test set varies as in Kallenberg \cite[Theorem~3.4]{K}.
Kallenberg credits M\"onch (1970) for a weaker formulation and Kallenberg and Grandell (1973) for independent results \cite[p.~37]{K}.
The cumulative path of such a measure on an interval is nondecreasing.
Our paths need not have bounded variation. Even in one dimension, two test values need not determine their law.

Cuesta-Albertos, Fraiman and Ransford \cite{CFR} studied determining sets
of one-dimensional projections and their algebraic obstructions.
Theorem~\ref{degree} uses a single exponential value per chosen step
test. Time subdivision makes the \emph{degree} of a vanishing polynomial
decisive, including for finite sets of test values. The grouped-sample
problem for finite mixtures \cite{VS} also asks for a least group size.
Here the mixing law can be nonatomic and the group size is governed by
regularity of the paths being mixed.

\lead{Bridges and random potentials.}
The action \eqref{pot} is related to the Onsager--Machlup functional
\cite{Zeitouni}. We use an equivalent test diffusion and marginal
concentration to extract an average of exponential actions. Deterministic
diffusions sharing bridges and their reciprocal characteristics have
a substantial theory, including \cite{RT}. Proposition~\ref{finite}
recovers the joint distribution of integrated invariants and endpoints
inside a mixture. Positive random transfer operators and infinite polymer
measures appear in Bakhtin and Khanin \cite{BK}, and size bias by the
partition function in Berger and Lacoin \cite{BL}. Here the normalization
in \eqref{perron} preserves an exact equality of observed laws and leads
to conditionally independent equilibrium diffusions.

\lead{Imperfect observations.}
Shapiro and Silverman \cite{SS} studied alias-free random sampling.
Clark and Crisan \cite{CC} studied when a diffusion state can be known
from continuous observations of a function of it, including information
from quadratic variations. Here the number of particles, the space and
the function are all unknown. Only the averaged response enters the bit
law, and labels need to be recovered at the level of laws. Prokaj,
R\'asonyi and Schachermayer \cite{PRS} studied how stochastic integration
can hide a constant drift. Theorem~\ref{free} keeps the observation equal
to the position itself and places the randomness in a smooth spatial
field with a prescribed information rate.

\section*{Acknowledgments}
This work was produced with material assistance from Beyond, a research system operated by Nth Research Collective.
Beyond assisted with the literature search, the development and checking of the proofs and the text.
The author accepts full responsibility for all mathematical claims and proofs. This preprint has not been peer reviewed.

\end{document}